\documentclass[11pt,a4paper,twoside]{article}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{lmodern,microtype}
\else
  \usepackage{lmodern}
\fi
\usepackage{amsmath,amssymb,amsthm,mathtools}
\ifXeTeX
  \DeclareMathSizes{10.95}{10.95}{8}{7}
  \DeclareMathSizes{10}{10}{7}{5}
  \DeclareMathSizes{9}{9}{7}{5}
\fi
\usepackage{booktabs,array,enumitem,graphicx}
\usepackage[a4paper,hmargin=27mm,top=26mm,bottom=27mm,headheight=15pt]{geometry}
\usepackage{fancyhdr,xcolor}
\definecolor{ink}{HTML}{18324C}
\definecolor{tealblue}{HTML}{006355}
\definecolor{copper}{HTML}{99431C}
\newcommand{\PaperTitle}{Information-Theoretic Distributed Point Functions over Finite Abelian Groups and Fast Unit Answers for Private Information Retrieval}
\newcommand{\ShortTitle}{Information-Theoretic DPFs and Private Retrieval}
\usepackage[breaklinks=true,bookmarksnumbered=true,bookmarksdepth=2,
 colorlinks=true,linkcolor=ink,urlcolor=tealblue,citecolor=tealblue,
 pdfauthor={Junru Li},pdftitle={\PaperTitle}]{hyperref}
\setlist{topsep=4pt,itemsep=2pt,parsep=1pt,leftmargin=*}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\numberwithin{figure}{section}
\numberwithin{table}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\Gen}{\mathsf{Gen}}
\newcommand{\Eval}{\mathsf{Eval}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\om}{\omega}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}

\newcommand{\calU}{\mathcal U}
\newcommand{\calP}{\mathcal P}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\digits}{\operatorname{ds}}

\title{\Large\bfseries Information-Theoretic Distributed Point Functions\\
 over Finite Abelian Groups and Fast Unit Answers\\
 for Private Information Retrieval}
\author{Junru Li\thanks{This work was primarily generated by GPT-6.3 Astra.
The author understands the research questions and the results but does not
understand the intermediate steps of the proofs.}}
\date{December 17, 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct information-theoretic distributed point functions (DPFs)
over every finite abelian group $G$. Each of $2t+1$ servers uses its key
to compute a share of a function that takes a prescribed value at one
secret address and is zero elsewhere. Any $t$ keys have the same joint
distribution for every choice of the address and value, giving perfect
privacy even against computationally unbounded coalitions of $t$ servers.
For fixed $t,G$, the keys have
$2^{O_{t,G}((\log\log N)^2)}$ bits and evaluation at one of the $N$
addresses takes $N^{o(1)}$ time. We also give a bound linear in the bit
length of a group element, with a constant independent of $G$.

The same construction gives a one-round protocol for private information
retrieval from $r$ copies of a database. For each fixed $r\ge3$, a single
protocol uses $2^{O_r((\log\log N)^2)}$ bits of communication and computes
a server's whole answer on a unit vector in $N^{o(1)}$ time. It has
perfect correctness and privacy against any $r-1$ servers and needs no
database preprocessing. The key step is to keep the client's decoding
coefficients private and send each server just one of the records used
to build the DPF.
\end{abstract}

\section{Introduction}
Suppose a survey offers $N$ choices. A participant wants to add one vote
to choice $\alpha$ without telling any one server which choice it was.
The vote is a vector of $N$ entries, all zero except for a single 1.
The participant can split this vector into random vectors that add up to
the vote and send one to each server. This hides the choice, but one
person must send an entire vector to each server just to cast one vote.

A \emph{distributed point function} (DPF)~\cite{GI} replaces each vector
by a key. At any position $y$, a server can use its key to compute the
entry that would have been in its vector. When we add the entries across
servers, we get the value $\beta$ at position $\alpha$ and zero everywhere
else. A survey uses $\beta=1$. Allowing other values lets us record a
weight or update a balance. The question is how short the keys can be
when several servers may pool everything they receive.

\subsection{What the Output Group and the Privacy Threshold Mean}
An abelian group $G$ is a set with an addition law. We can add in any
order, zero changes nothing, and every element has an additive inverse.
For example, a counter modulo $4$ takes values in $\Z/4\Z$.
Two votes for the same choice give $1+1=2$ in this group.
Writing each vote as the two bits $01$ and taking the bitwise exclusive
or (XOR) gives $00$. The difference is the carry. A DPF for bits cannot
be used one bit at a time to implement every counter.

For a histogram, each server adds the shares it computes for all
participants at a given bin. Adding these sums across servers gives the
bin count modulo the counter size. A modulus larger than the number of
voters suffices for an exact count. With fresh randomness for every vote,
a group of up to $t$ servers learns nothing from its keys about any of
the votes, even with unlimited computing power. This is \emph{perfect
$t$-privacy}. Published counts can of course reveal information. A full
histogram still requires work across bins, and enforcing one valid vote
per client is a separate problem.

The same private update operation appears in anonymous messaging and
broadcast~\cite{Riposte,Spectrum}. Related work on private heavy hitters
asks which items occur often~\cite{HH}. These applications help explain
why both the length of a key and the cost of evaluating one position
matter. Our bounds are asymptotic. The explicit constants in
Sections~\ref{sec:prime} and~\ref{sec:parameters} can make full vectors
cheaper for databases of practical size.

\subsection{A Private Read with Three Servers}\label{sec:example}
Private information retrieval (PIR)~\cite{CGKS} uses the same vector to
\emph{read} one entry. Suppose three servers have identical copies of
$x=(1,0,1,1)$. The client wants the bit at position $\alpha=2$, numbering
from zero. Let $e_2=(0,0,1,0)$. The dot product $x\cdot e_2$ gives the
desired bit. All arithmetic in this example is modulo two.

The client picks two independent uniform four-bit strings $q_1,q_2$ and
sets $q_3=e_2+q_1+q_2$. Here is one possible run.
\[
 \begin{array}{c@{\qquad}c@{\qquad}c@{\qquad}c}
  \text{Server }i &\text{Query }q_i&\text{Positions added}&
  \text{Reply }x\cdot q_i\\ \hline
  1&(1,1,0,0)&0,1&1\\
  2&(0,0,1,1)&2,3&0\\
  3&(1,1,0,1)&0,1,3&0
 \end{array}
\]
The replies add to $1$, as required. Any two queries are uniformly
distributed together. Indeed, fixing two queries and the desired index
determines the missing query uniquely. Thus even two servers comparing
their queries learn nothing about the index.

This simple protocol sends $3N$ query bits. To use much shorter queries
we allow each server to return a vector of bits. A client holding suitable
coefficients can combine the vectors to recover just $x_\alpha$.
For a given position $y$, the server's \emph{unit answer} is the whole
vector it would return if the database were $e_y$. The server is given
$y$ directly. On a general database it can add one such vector for each
position containing a 1. This distinction accounts for the factor of
$N$ between the two running times below.

\subsection{Prior Work}\label{sec:context}
\paragraph{From private reads to short keys.}
Gilboa and Ishai introduced DPFs~\cite{GI}. Boyle, Gilboa and Ishai
developed function secret sharing, which also allows functions with
more than one nonzero entry~\cite{BGI,BGI2}. The computational approach
uses a short secret seed to generate values that an efficient observer
cannot distinguish from random values. Boyle, Gilboa, Ishai and
Scholl~\cite{Survey} survey these methods and their applications.

Information-theoretic DPFs protect against observers with unlimited
computing power. Many short-key constructions use ideas from PIR.

\paragraph{Communication in PIR.}
In the model of Chor et al.~\cite{CGKS}, no single server learns
the requested index. For any fixed number $k\ge3$ of servers, Beimel, Ishai,
Kushilevitz and Raymond~\cite{BIKR} improved on the earlier
$O(N^{1/(2k-1)})$ communication bound.

A locally decodable code lets a decoder read a few positions of a
possibly corrupted codeword to recover one message bit. Suppose it
chooses the positions before reading and each position on its own
hides the requested index. A client can ask a different server for
each position, with each server storing the codeword. Colluding
servers may still learn the index by comparing positions.

Assuming there are infinitely many Mersenne primes,
Yekhanin~\cite{Y} obtained three-query codes of subexponential length
for infinitely many message lengths. Efremenko~\cite{Efr} removed
this assumption using matching vectors.

\paragraph{Share conversion.}
A share conversion~\cite{BIKO} lets each party change its own share of
one value into a share of a related value. For instance, one may want
the new shares to add to 1 when two addresses agree and to 0 otherwise.
Matching vectors encode addresses so that equal addresses and unequal
addresses produce inner products in disjoint sets. This turns equality
into a question about the value of one inner product. Efremenko's codes
and the PIR of Dvir and Gopi exploit this idea~\cite{Efr,DG}.
For three servers, the choice of moduli affects whether the required
conversion exists and how long the shares must be. Paskin-Cherniavsky
and Schmerler~\cite{PS} and Paskin-Cherniavsky and
Nissenbaum~\cite{PN} studied these two issues.

\paragraph{Information-theoretic DPFs.}
Boyle, Gilboa, Ishai and Kolobov~\cite{BGIK} used share conversion to
obtain information-theoretic DPFs. They gave a four-server scheme with
perfect privacy for odd prime powers and a three-server scheme with
statistical privacy for prime outputs. Statistical privacy allows a small
difference between the distributions seen for two secrets. Perfect
privacy requires equality of the distributions.

\paragraph{General groups and collusion.}
Li, Ke and Zhang~\cite{LKZ} gave a general way to turn share conversions
into DPFs. Their four-server construction for powers of two supplies the
missing factors for arbitrary finite abelian groups. Their eight-server
construction for a prime $p$ adds only $O(\log p)$ bits for the output
size. They also treated collusions using the geometric PIR of Woodruff
and Yekhanin~\cite{WY}. For fixed parameters that construction gives a
positive power of $N$ in the key bound. Deng and
Zhang~\cite{DZ} subsequently shortened keys for one-server privacy
and prime outputs using the matching vectors and derivatives of Ghasemi,
Kopparty and Sudan~\cite{GKS}.

Ke and Zhang~\cite{KZ} studied how to detect incorrect replies in
two-server PIR. Li, Ke and Zhang~\cite{LKZ} used DPFs to verify replies
from more servers. Ke et al.~\cite{Rings} studied error detection over
rings. Here correctness assumes that servers follow the protocol.

\paragraph{Collusion and recent PIR bounds.}
Alon~\cite[Theorem~3.1]{Alon} ruled out a direct extension of the
matching-vector framework of Alon, Beimel and Lasri~\cite{ABL}
to $t\ge2$ using linear shares. Section~\ref{sec:obstruction} explains
why. For fixed $t$, Alman, Huang and Yeo~\cite[Theorems~5.8 and~6.3]{AHY}
used nonlinear sharing and generalized share conversion to obtain
$t$-private PIR on $t+1$ servers with subpolynomial communication.

Write $w=\ceil{\log N}$ and $J=\ceil{\log(w+2)}$, with binary
logarithms. Ragavan~\cite{R} and Ball, Podolskii and Prior~\cite{BPP}
obtained two-server PIR with $2^{O(J^2)}$ communication. The latter
also gave the three-server DPFs in Table~\ref{tab:prior}. For two-server
arithmetic PIR, Wang~\cite[Theorem~1]{W} achieved $2^{O(J^2)}$ field
elements of communication with error at most $2^{-N}$.
Zyskind~\cite{Z} extended the binary PIR bound to any fixed number
of servers with privacy against all but one, and gave binary DPFs
on $2t+1$ servers.

\paragraph{Server work and preprocessing.}
Beimel, Ishai and Malkin~\cite{BIM} allowed servers to prepare extra
data before the queries arrive. Boyle et al.~\cite{BIPW} asked how
to read a few positions of an encoded database while hiding the
requested index from an observer of these reads. Canetti, Holmgren
and Richelson~\cite{CHR} studied doubly efficient single-server PIR
with an encoded database and a short client key. Ragavan~\cite{R}
and Zyskind~\cite{Z2} studied online time after polynomial
preprocessing in the multi-server setting. Our unit-answer time
measures the cost of a reply on $e_y$ when $y$ is given directly.
We require no preprocessing of the database.

\begin{table}[t]
\centering
\caption{Selected upper bounds on the number of bits in one DPF key.
All rows have perfect privacy. Here $n$ counts servers, $t$ counts
colluding servers, $S=\sqrt{\log N\log\log N}$, and $g=\ceil{\log|G|}$.
Also, $J=\ceil{\log(\ceil{\log N}+2)}$, $p$ is prime, and $U_3=(\log N)^{1/3}(\log\log N)^{2/3}$.}\label{tab:prior}
\small
\setlength{\tabcolsep}{3.6pt}
\renewcommand{\arraystretch}{1.12}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcccl@{}}
\toprule
Construction & $n$ & $t$ & Output group & Key length \\
\midrule
Boyle et al.~\cite{BGIK} &4&1& $\Z/p^a\Z$, $p$ odd & $2^{O_{p,a}(S)}$ \\
Li et al.~\cite{LKZ} &4&1& $\Z/2^a\Z$ & $O(a\,2^{6S})$ \\
Li et al.~\cite{LKZ} &8&1& $\Z/p\Z$ & $O(2^{10S}+\log p)$ \\
Deng and Zhang~\cite{DZ} &6&1& $\Z/p\Z$ & $2^{O_p(U_3)}$ \\
Ball et al.~\cite[Thm.~27]{BPP} &3&1& selected $\F_p$ & $2^{O(J^2)}$ \\
Ball et al.~\cite[Thm.~30]{BPP} &3&1& $\F_2$ & $2^{O(J^3)}$ \\
Zyskind~\cite[Thm.~1.2]{Z} &$2t+1$&$t$& $\F_2$ & $2^{O_{t,\varepsilon}(J^2)}$ \\
\midrule
Theorem~\ref{thm:uniform} &$2t+1$&$t$& arbitrary $G$ & $g\,2^{O_t(J^2\log(2J))}$ \\
Theorem~\ref{thm:primary} &$2t+1$&$t$& fixed $G$ & $2^{O_{t,G}(J^2)}$ \\
\bottomrule
\end{tabular*}
\end{table}

\subsection{Research Questions}\label{sec:questions}

\paragraph{Private updates with a prescribed addition law.}
Li, Ke and Zhang~\cite{LKZ} asked for subpolynomial DPF keys against
collusions of size $t>1$. In light of the binary result of
Zyskind~\cite{Z}, can we retain $2t+1$ servers and perfect privacy
for any prescribed finite abelian group? How do the key length and
the cost of evaluating one address depend on $t$ and $G$?

\paragraph{Private reads with a single protocol.}
Zyskind~\cite[Theorem~1.1]{Z} gives $O_{r,\varepsilon}(N^\varepsilon)$
time for the complete unit answer with $2^{O_{r,\varepsilon}(J^2)}$
communication for every fixed $\varepsilon>0$. Choosing a smaller
$\varepsilon$ may increase the constant in the communication exponent.
For each fixed $r\ge3$, can one protocol achieve $N^{o(1)}$ unit-answer
time and $2^{O_r(J^2)}$ communication together, without database
preprocessing? This is the point-evaluation question in
\cite[Section~7]{Z}. Appendix~A of that paper treats two servers.

\subsection{Our Contributions}\label{sec:contributions}
We construct perfectly private DPFs on $2t+1$ servers for all finite
abelian output groups. For fixed $t,G$, our keys have $2^{O_{t,G}(J^2)}$
bits and one evaluation takes $N^{o(1)}$ time. We also bound the cost
when $t$ and $G$ vary. By letting the client perform the last sum in
the same equality test, we obtain a single PIR protocol with the two
bounds in Section~\ref{sec:questions}.

\paragraph{Model and notation.}

The \emph{dealer} creates the keys. We call the secret value $\beta$
the payload. We use $[r]=\{1,\ldots,r\}$ for server numbers and start
database addresses at zero.
Let $N\ge2$, $t\ge1$, $n=2t+1$ and
\[
 w=\ceil{\log N},\qquad J=\ceil{\log(w+2)},\qquad K=\binom{2t+1}{t},
 \qquad \Lambda=\ceil{\log(2KJ)} .
\]
We make one intermediate or \emph{virtual} record per coalition of
$t$ servers, hence $K$ records. Write $[y=\alpha]$ for 1 if the two
addresses agree and 0 otherwise. For $0\le\alpha,y<N$ and $\beta\in G$
we require
\begin{equation}\label{eq:dpf}
 (k_1,\ldots,k_n)\gets\Gen(\alpha,\beta),\qquad
 \sum_{j=1}^n\Eval_j(k_j,y)=\beta[y=\alpha].
\end{equation}
The dealer runs $\Gen$ once. Any $t$ keys jointly hide $(\alpha,\beta)$.
Each server evaluates its key deterministically at any public address
$y$ without further messages. For every output of $\Gen$, equality
holds at every address.

We give bit bounds for a nontrivial finite abelian group supplied as a
product of nontrivial cyclic groups with standard integer coordinates. The trivial
group needs no keys. Set $g=\ceil{\log|G|}$. A mixed-radix encoding uses $g$
bits, and integer multiplication on $G$ means repeated addition.
With fair random bits, we sample uniformly from a set of size $M>1$
by drawing $\ceil{\log M}$ bits and retrying if the resulting integer
is at least $M$. The accepted value is exactly uniform.
The expected number of trials is $2^{\ceil{\log M}}/M<2$. We bound the expected time for
key generation and the worst case for key length and evaluation.

The constant in $O_{t,G}$ may depend on $t,G$ and is independent of
$N$. Without subscripts it is absolute. Both $J^2$ and $J^2\log(2J)$
are $o(\log N)$, so either exponent gives subpolynomial keys for
fixed $t,G$.

\paragraph{DPF bounds.}
Our $2t+1$ servers are necessary for sublinear keys at fixed $t$
(Section~\ref{sec:keys}). For very large primes, the additive $\log p$
term of Li et al.~\cite{LKZ} can still give a shorter key
(Table~\ref{tab:prior}).

\begin{theorem}[Group-uniform bound]\label{thm:uniform}
For every $t,N,G$ as above, put $\calU=K^2J^2\Lambda$.
There is a DPF satisfying~\eqref{eq:dpf} with perfect $t$-privacy,
key length at most $g\,2^{O(\calU)}$ bits per server and expected generation
time $2^{O(\calU)}\poly(g)$. Point evaluation takes at most
$2^{O(Kw+\calU)}\poly(g)$ bit operations. All constants in these bounds
are absolute. The construction only needs the separation of the even
prime-power part of $G$ from its odd-order part.
\end{theorem}

The \emph{primary decomposition} $G=\prod_{p\mid |G|}G_p$ separates
the primes. For example, a residue modulo 12 is determined by its
residues modulo 4 and modulo 3. Write $g_p=\ceil{\log|G_p|}$ and
$\exp(G_p)=p^{a_p}$, the largest order of a cyclic factor in $G_p$.
Put
\begin{equation}\label{eq:primeExponent}
 \begin{split}
 D_p&=J+\ceil{\log(2K)}+\ceil{\log(2+p+a_p)},\qquad
 b_p=\ceil{a_p\log p},\\
 \calP_p&=(KpD_p+a_p)\big(J+\ceil{\log(2+b_p)}\big).
 \end{split}
\end{equation}

\begin{theorem}[Primary components]\label{thm:primary}
With the primary decomposition supplied, a perfectly $t$-private DPF on
$2t+1$ servers has per-server key length at most
\begin{equation}\label{eq:hybrid}
           \sum_{p\mid |G|} g_p\,2^{O(\min\{\calU,\calP_p\})}.
\end{equation}
The constant is absolute. The prime-power construction has a finite
bound in Theorem~\ref{thm:finite}. Its direct evaluation cost is given
there separately. For fixed $t,G$ a blocked construction achieves
$2^{O_{t,G}(J^2)}$ bits per key and expected generation time at most
$2^{O_{t,G}(J^2)}$. The logarithm of its point-evaluation time is
\[
 O_{t,G}\left(J^2+w\,\frac{(\log(2J))^3\log(2+\log(2J))}{J}\right)=o(w).
\]
\end{theorem}

For example, if $t=2$ and $G=(\Z/4\Z)^r\times(\Z/9\Z)^s$,
we have $K=10$ and key size $(r+s)2^{O(J^2)}$. Each prime uses one
address computation for all its copies. For fixed $t,p$ the quadratic
exponent persists up to $a_p=O(J)$ with a factor $g_p$
(Section~\ref{sec:fast}). A bound $g\,2^{O_t(J^2)}$ uniform in $G$
remains open.

\newpage
\paragraph{PIR bound.} When the client keeps the final weights for
decoding, the same construction gives a private read.

\begin{theorem}[One protocol for subpolynomial unit-answer time]\label{thm:pir}
Fix an integer $r\ge3$. There is a single one-round PIR protocol for
every $N\ge2$ in which $r$ servers hold identical copies of an $N$-bit
database. It is perfectly correct and perfectly private against any
$r-1$ servers. Total communication in both directions and total client
time are each $2^{O_r(J^2)}$. Each server computes its entire answer
on a unit vector in $N^{o(1)}$ time and on an arbitrary database in
$N^{1+o(1)}$ time. The protocol uses no advice or database preprocessing.
For a fixed query the answer is linear in the database. For a fixed
target and fixed client coins the decoder is linear in the answers.
\end{theorem}

For every fixed $\delta>0$ the unit-answer time is eventually below
$N^\delta$. The protocol in Section~\ref{sec:pir} needs no choice of
$\delta$.

\section{Technical Overview}\label{sec:overview}
In Section~\ref{sec:example} every query was as long as the database.
How can we describe the same equality test with much shorter queries?

\subsection{From a Private Read to a Test for Equality}\label{sec:oldmethod}
On a database $e_y$ with a single 1 at position $y$, the answer to
a PIR query for $\alpha$ is $[y=\alpha]$. If the client simply adds
the replies, each query already acts as a key for a share of this
test~\cite{BGIK}. More generally, let $q_i$ be the query to server
$i$, $F_i(q_i,y)$ its reply on $e_y$, and $c_i$ the client's private
vector of weights. A linear decoder gives
\[
                   [y=\alpha]=\sum_i c_i\cdot F_i(q_i,y).
\]
For a DPF we need the identity in arithmetic compatible with $G$,
so that multiplying by $\beta\in G$ gives the desired update.
A server must also be able to evaluate after the client leaves.
Giving it both $q_i$ and $c_i$ could disclose $\alpha$.

One route to this identity uses matching vectors. Equality of
addresses can be tested by one inner product, and a share conversion
turns shares of that inner product into local outputs whose sum
detects a match~\cite{BIKO,BGIK,LKZ}.

\subsection{Why Raising the Privacy Threshold Is Difficult}\label{sec:obstruction}

In the matching-vector approach of Alon, Beimel and Lasri~\cite{ABL},
the servers hold shares of a number $s$ modulo $m$. In the normalization
used here, a match gives $s=1$ and a mismatch gives $s$ in a known
nonempty set $S\subseteq(\Z/m\Z)\setminus\{1\}$. Can we hide $s$ from a larger
coalition by changing only the
sharing scheme and keeping the same type of local test?

Suppose $k$ servers receive shares $a_1,\ldots,a_k$ of $s$ from a linear
$(t+1)$-out-of-$k$ sharing scheme over $\Z/m\Z$. Any $t$ shares hide $s$
and any $t+1$ recover it. Server $i$ sees only $a_i$ and applies a
function $C_i$ with values in the field $\F_q$. The test must satisfy
\[
 \sum_{i=1}^k C_i(a_i)
 \begin{cases}
   \ne 0 & \text{if }s=1,\\
   = 0   & \text{if }s\in S
 \end{cases}
 \qquad\text{for every valid sharing.}
\]
For $2\le t\le k-1$ and a prime power $q$ with $\gcd(m,q)=1$,
Alon~\cite[Definition~2.6 and Theorem~3.1]{Alon} proves that this is
impossible. The linearity assumption concerns the original sharing.
The functions $C_i$ may be nonlinear. Even a common random string
independent of the input shares would give no advantage for a test
that must always be correct. Fixing that string would give a forbidden
collection of deterministic functions.

\paragraph{The obstruction with three servers.}
Take $t=2$, $S=\{0\}$ and ordinary additive shares $a,b,c$ with
$a+b+c=s$ modulo $m$. On every sharing of zero we would need
\[
                  C_1(a)+C_2(b)+C_3(-a-b)=0 .
\]
Write $f_i(x)=C_i(x)-C_i(0)$. The three constants sum to zero, so
the equation still holds with $f_i$ in place of $C_i$. Setting first
$b=0$ and then $a=0$ gives $f_1(x)=f_2(x)=-f_3(-x)$. Calling this
common function $f$, we get $f(a+b)=f(a)+f(b)$. Thus
$m f(x)=f(mx)=f(0)=0$. Since $m$ is invertible in $\F_q$, $f$ vanishes
everywhere. The three outputs then sum to zero even when $s=1$.
This illustrates one case of Alon's theorem.

\subsection{Preparing Products before Evaluation}\label{sec:masks}
We start with random strings whose XOR is the address $\alpha$.
Expanding the equality test at a public address $y$ produces products
of bits from different records. A single record cannot evaluate
such a product on its own. Following Zyskind~\cite[Sections~3--6]{Z},
the dealer prepares the records jointly, before $y$ is known.
The dealer knows which pairs of bits can occur, even though $y$
will determine which terms are needed. Suppose one record contains
a bit $X$ and another contains a bit $u$.
For this pair the dealer draws a fresh fair bit $b$ and appends
\[
       b\quad\text{to the first record},\qquad
       v=b+Xu\pmod 2\quad\text{to the second}.
\]
The local contributions $-b$ and $v$ add to $Xu$. A server knowing
only $u$ could draw a uniform bit, but it could not ensure
$v-b=Xu$ for the particular $b$ in the other record. The dealer
can enforce this relation using both inputs. The servers receive the
masked products in their keys, so they need no conversion from linear
shares of a single matching value $s$. This is why Alon's theorem does not rule out
our construction. Evaluation remains local, and
Section~\ref{sec:privacy} proves privacy for all the masks together.

\paragraph{Why one mask per pair is only a start.}
Consider two products, $X_1X_2$ in one record and $u_1u_2$ in
another. With $v_i=b_i+X_i u_i$, the identity
\[
 X_1X_2u_1u_2
    =v_1v_2-b_1b_2-b_1X_2u_2-b_2X_1u_1
\]
holds by expansion. The first two terms can be evaluated locally.
Each of the last two terms still uses both records, but it uses
only one of the two incoming bits $u_1,u_2$. This is the kind of
progress we need. With many factors, reducing the number of incoming
bits by just one per step would take too many steps. We need to
remove a fixed fraction of them at once.

\subsection{How to Keep the Keys Short over Different Groups}\label{sec:two-routes}
We incorporate records one at a time. At each step, a term has
bits from one old record and bits from the incoming record.
We set aside the local part and repeat the reduction on the remainder.
Once few incoming bits are left, the dealer can include their products
in the list of weights and proceed to the next record.

Removing a fixed fraction of at most $w$ bits takes $O(\log w)=O(J)$
layers. If each layer multiplies the list length by $2^{O(J)}$,
the total factor for a fixed number of records is $2^{O(J^2)}$.
The challenge is to make this work with the prescribed addition law.

\paragraph{One bound for all groups.}
A method whose cost grows rapidly with a prime divisor of $|G|$ can
be expensive even for a single large prime. We adapt Wang's integer
masks for two-server arithmetic PIR~\cite[Lemmas~2--6]{W}.
We express a function of incoming bits as a sum of periodic functions.
For example, a parity sign depends only on the positions used in
the parity. The aim is to leave fewer such positions in each term
of the remainder.

Many tests of the incoming bits must work together to achieve this.
Keeping a separate counter for every test would leave too many
possibilities for the evaluator to consider. We use auxiliary primes
to weight the test results and keep one integer sum for each table.
Different choices with the same sum can then be processed together.
The lists of tests can still grow by a factor
$2^{O_t(J\log(2J))}$ per layer. This explains the extra logarithm
in Theorem~\ref{thm:uniform}. Sections~\ref{sec:counter}--\ref{sec:account}
give the construction.

\paragraph{A quadratic exponent for fixed groups.}
For fixed $G$ we can treat each prime separately. We extend Ragavan's
binary interpolation argument~\cite[Sections~5--6]{R} to fields of
prime order $p$. The resulting polynomial uses masks for individual
bits, which keeps the list growth within the $2^{O_{t,G}(J)}$ budget
per layer. The remaining issue is that a polynomial identity modulo
$p$ can fail modulo $p^a$.

For example, a term with coefficient 2 disappears modulo 2 but can
contribute modulo 4. Dropping it could give a wrong answer. We keep
every such term and count the factors of $p$ in its coefficient.
At each active step a surviving term either loses a fixed fraction
of its incoming bits or gains a factor of $p$.
After $a$ gains that term vanishes modulo $p^a$. The count follows
the term even when a new record enters. Consequently there are at most
$a-1$ exceptional steps along an entire surviving path.
Sections~\ref{sec:field} and~\ref{sec:prime} prove these claims.

\subsection{Who Performs the Last Sum?}\label{sec:lastsum}
For a DPF, follow the replicated assignment of
Zyskind~\cite[Section~6]{Z}. For each possible coalition of $t$ out of
$2t+1$ servers, make one virtual record and give it to the $t+1$
servers outside that coalition. The dealer splits each weighted payload
among those same holders using fresh additive shares. Every coalition
of size $t$ misses a whole record and at least one share of every
weighted payload. Section~\ref{sec:keys} shows why these two facts
give joint privacy. Section~\ref{sec:parameters} studies how the record
count changes if more servers are available.

For PIR, stop before this distribution. Make $r$ records and send one
to each of $r$ servers. The client keeps the final weights and combines
the answers when they arrive. We still keep all the shares used
\emph{inside} the construction of a record. This distinction is why
the privacy of $r-1$ queries follows from the intermediate records.
The final DPF keys alone do not give this guarantee.

\subsection{Why a Short Key Can Still Be Slow to Evaluate}\label{sec:speedidea}
The expansion in~\eqref{eq:start} guesses one address per record,
subject to an XOR constraint. Even with two records, listing the
$2^w$ choices for the first would take at least $N$ steps.

We follow the block approach of Zyskind~\cite[Section~5]{Z}.
First solve the equality problem on short blocks of address bits.
For each block, keep a short record and a longer table of answers.
Use the table entries as individual bits in the first reductions.
Only a few blocks still appear in a surviving product after those
reductions. At that point, expand the short records of just those
blocks. The ordered polynomial formula of~\cite[Lemma~2.1]{Z2}
bounds the time needed to list the terms at each step.

The choice of block size makes the two costs compatible. For example,
the binary schedule in Section~\ref{sec:binary} uses blocks of about
$J^2/(\log(2J))^2$ bits. With $L$ blocks, the main contributions to
the logarithm of the unit-answer time are
\[
                O_r(J^2) \quad\text{and}\quad O_r(LJ\log(2J)).
\]
The first covers evaluation on one choice of block records and
listing all answer coordinates. The second covers the reductions
across blocks, including enumeration of possible short strings
when we switch lists. Since
$L=O(w(\log(2J))^2/J^2)$, the second is
$O_r(w(\log(2J))^3/J)=o(w)$. Both contributions are sublinear in
the address length $w$. This is how one choice of parameters achieves
$N^{o(1)}$ time without an input $\varepsilon$. Section~\ref{sec:fast}
gives the general evaluation bound, and Section~\ref{sec:pir} checks
the cost of computing the complete answer vector.

\section{The Local Expansion and the Keys}\label{sec:keys}
The aim is to split the test $[y=\alpha]$ into computations that the
servers can perform separately. The dealer can use the secret address
but has to finish before learning $y$. Each server will know $y$ but
see only a fraction of the dealer's data.

The \emph{exponent} of $G$ is the smallest positive integer $M$ for
which adding any element of $G$ to itself $M$ times gives zero.
For example, the exponent of $\Z/4\Z\times\Z/2\Z$ is 4. Hence we may
reduce every integer multiplier modulo $M$.

Set $A=\Z/M\Z$. For a first reading one may take $G=A=\F_2$ and
$R=A$. In general, we sometimes work in a free
$A$-algebra $R$ with a basis starting with 1. For the uniform
construction we use rank at most two. The prime-power construction
uses $A$ itself. We seek an identity
\begin{equation}\label{eq:identity}
 [y=\alpha]=\sum_{i=1}^K\sum_{z\in I_i} c_{i,z}\,F_{i,z}(q_i,y)
                   \quad\text{in }R .
\end{equation}
Read one term of~\eqref{eq:identity} as a local answer multiplied
by a weight. The index $i$ names the record. The index $z$ chooses one
coordinate of that record's answer.

The dealer prepares the records $q_i$ so that any $K-1$ of them
jointly hide $\alpha$. The index sets are public and fixed in advance.
The dealer computes $c_{i,z}$ without $y$. A local function $F_{i,z}$
uses only $q_i,y$. If $R$ has basis $(e_h)$, apply projection $\pi$
onto the first coordinate and replace $cF$ by
$\sum_h\pi(ce_h)F_h$ where $F=\sum_h F_he_h$.
This gives~\eqref{eq:identity} over $A$.

\begin{lemma}[Distribution of the keys]\label{lem:holders}
If~\eqref{eq:identity} is over $A$, a key of at most
$\sum_i |q_i|+g\sum_i|I_i|$ bits suffices, where $|q_i|$ is bit length.
\end{lemma}
\begin{proof}
Index the virtual records by the $t$-subsets $S_i$ of $[n]$.
Give $q_i$ to each member of $H_i=[n]\setminus S_i$.
Independently for each $i,z$, draw uniform additive shares
$(b_{i,z,j})_{j\in H_i}$ in $G$ subject to sum $\beta c_{i,z}$.
Server $j$ returns
$\sum_{i:j\in H_i}\sum_z F_{i,z}(q_i,y)b_{i,z,j}$.
Summing over $j$ proves correctness. A coalition $T$ of size $t$ misses
the record indexed by $T$. It misses at least one share of each scalar
because $|H_i|=t+1$. Conditional on all the records, dealer coefficients
and secrets, its visible scalar shares are jointly uniform. This proves
privacy for $T$ and hence for its subsets.
\end{proof}

\paragraph{Why we need at least $2t+1$ servers.}
Suppose the output group is nontrivial and $t$ is fixed.
With fewer servers the additive model forces some key to have length
linear in $N$ or greater.
With at most $2t$ parties partition them into two coalitions of size at
most $t$. Write $X,Y\in G^N$ for their respective sums of evaluations
at all inputs. Each marginal is independent of the secret. Taking
$\beta=0$ gives $X\overset d=-Y$. Taking arbitrary $\alpha,\beta$ then
gives $X\overset d=X+\beta e_\alpha$. Hence $X$ is uniform on $G^N$ and
each coalition has at least $N\log|G|$ bits of key entropy.
Here the shifts $\beta e_\alpha$ generate all vectors in $G^N$,
so invariance under them gives equal probability to every vector.
A coalition can compute its whole vector from its keys. With fixed-length
encodings, some key has at least $N\log|G|/t$ bits. Even with variable
lengths, a bound of $m$ bits per key gives fewer than $2^{t(m+1)}$
possible tuples, so $m>N\log|G|/t-1$. The PIR client in
Theorem~\ref{thm:pir} keeps its own private coefficients, so this
argument does not apply to PIR.

\subsection{Products of Local Bits}
To see where the products come from, first split the address itself
into random strings. A guess for the strings is correct exactly when
every guessed block is correct. Multiplying the block tests expresses
this logical condition using ordinary arithmetic.

Choose $w$-bit strings $r_1,\ldots,r_K$ uniformly subject to
$\bigoplus_i r_i=\alpha$. Every $K-1$ are uniform and independent.
For a public partition into $L$ blocks, start from the integer identity
\begin{equation}\label{eq:start}
 [y=\alpha]=\sum_{v_1\oplus\cdots\oplus v_K=y}
           \prod_{i=1}^K\prod_{b=1}^L [r_{i,b}=v_{i,b}].
\end{equation}
The initial list at record $i$ contains all block indicators. Call a
public index of a local bit a label. We distinguish occurrences of a
label in a product. After incorporating the first $j$ records,
each term of the processed part consists of a public scalar, a
dealer factor and a product of bits belonging to one record $i\le j$.
The remaining factors in~\eqref{eq:start} are unchanged.

To incorporate record $j+1$, write $X_\gamma$ for bits of the old
record $i$ and $u$ for bits of the incoming record. The product has the
form $X_W U$ with $X_W=\prod_{\gamma\in W}X_\gamma$ and $U$ a product
of incoming bits. We expand it into local terms by a sequence of
identities. A term may exit to the incoming record. Otherwise its old
product is updated and its remaining dependence on $u$ decreases,
subject to the exceptions quantified below. At termination the
dealer absorbs a short function of $u$ into the coefficient. Each
incorporation uses at most one dealer index per path. A Cartesian
product of these index sets and the final owner gives~\eqref{eq:identity}.
The public sum of the local terms of that owner with those indices is
$F_{i,z}$. In particular, the dealer need not enumerate the paths.

\subsection{Why the Records Are Private}\label{sec:privacy}
We now generalize the two-bit example in Section~\ref{sec:overview}.
Replace $X$ by a bit $X_\gamma$ from the old record and $u$ by a
specified function $f(u)$ of the incoming record. The dealer stores

\begin{equation}\label{eq:pad}
          b\ \text{at the old record},\qquad
          v=b+X_\gamma f(u)\ \text{at the incoming record},
\end{equation}
with $b$ fresh uniform in a specified finite cyclic group. The dealer
allocates all possible pairs of labels and probes in public order.
The selection of the arrays is independent of the point, the random
values and the paths later used by evaluation. The incoming probes
use only the original lists for that incorporation. The incoming
record can use its new bits when it next becomes an old record.

Fix any visible subset of the records. For two visible endpoints
the new entries are simulated from their records with fresh coins.
For exactly one visible endpoint the new entries are uniform even
conditional on the entire preceding history, by translation of the
independent pads. With neither endpoint visible there is nothing to
simulate. Derived bits at an endpoint are functions of its own data.
Induction proves privacy for any $K-1$ records. These are operations
of $\Gen$ inside a single machine. During $\Eval$ only the public
expansion and the labels in the supplied key are read.

\section{A Scalar Counter for Many Fourier Probes}\label{sec:counter}
Several tests of the incoming bits will be needed at once. We call
each test a \emph{probe}. Keeping separate counts for all these tests
would make evaluation slow. Instead we give each answer an integer
weight and add them. The table in Lemma~\ref{lem:counter} extracts the
information we need from the resulting single sum.

Fourier notation expresses a function as a sum of simple periodic
functions, called characters. Over binary inputs a character is just
a parity sign, $(-1)^{\eta\cdot x}$. To take averages we need to divide
by the alphabet size $\ell$. We therefore choose $\ell$ to be
relatively prime to the modulus.

For the uniform bound split $G$ into its odd-order component and
its $2$-primary component, omitting empty components. On the first take
$\ell=2$ and on the second take $\ell=3$, using the exponent $M$ of the
component in $A$. Thus $\ell$ is a unit. Set
\[
 R=A[Z]/(1+Z+\cdots+Z^{\ell-1}),\qquad \om=Z\bmod(1+Z+\cdots+Z^{\ell-1}).
\]
For $\eta,x\in\F_\ell^r$ put $\chi_\eta(x)=\om^{\eta\cdot x}$.
The identity $\sum_{j=0}^{\ell-1}\om^{cj}=\ell[c=0]$ for
$c\in\F_\ell$ proves Fourier inversion over $R$.
We write $\widehat F(\eta)=\ell^{-r}\sum_x\chi_{-\eta}(x)F(x)$.

\begin{lemma}[One integer coordinate]\label{lem:counter}
For each sufficiently large integer $B$ put $D=2^B$.
For both choices of $\ell$ one can take $m_0=\Theta(B/\log B)$,
$e=\Theta(\log B)$, $k_0=m_0 e=\Theta(B)$ and $d_0=\Theta(m_0)$.
There are positive integer weights $A_{jr}$ of sum $2^{O(B)}$ such that,
writing $x\in(\F_\ell^e)^{m_0}$ with digits represented by ordinary integers,
\[
 Z(x)=\sum_{j=1}^{m_0}\sum_{r=0}^{e-1} A_{jr} x_{jr},
\]
the following holds. For every integer $L_0\ge0$ there are tables
$P_x:\Z\to R$, supported on $[-L_0,L_0+D\max Z]$, satisfying
\begin{equation}\label{eq:counter}
 \ell^{-k_0}\sum_x \chi_{-\eta}(x)P_x(b+h Z(x))
        = [\eta=0][h=0]
\end{equation}
for $0\le h\le D$, $|b|\le L_0$, and every $\eta$ nonzero on fewer than
$d_0$ groups. The tables can be constructed in
$2^{O(B+\log(2+L_0))}\poly(\log(2M))$ bit operations.
\end{lemma}

\begin{proof}
We adapt the auxiliary primes of~\cite[Lemma 6]{W}. Take
$m_0=\ceil{32B/\log B}$ distinct primes $q_j$ in $[1024B,2048B]$,
which exist for large $B$ by the prime number theorem. They can be
found by trial division. Put
\[
 P=\prod_j q_j,\qquad e=\ceil{\log_\ell(2048B+1)},\qquad
 d_0=\floor{m_0/16},\qquad A_{jr}=(P/q_j)\ell^r .
\]
The stated weight bound follows from $\log P=O(B)$.
The encoding $\sum_r\ell^r x_{jr}$ runs through all integers in
$[0,\ell^e-1]$.

Let $F$ be an algebraically closed field of characteristic different
from $\ell$, with a primitive image of $\om$. Consider the matrix over
$F(T)$ with rows $x$ and columns $(h,\eta)$ given by
\[
            \chi_{-\eta}(x)T^{hZ(x)} .
\]
Delete from the product $P$ the unique prime equal to the characteristic,
if present, and denote the resulting product by $P'$. Specialize $T$
to an element $\tau$ of order $P'$. In each surviving group $j$,
$\tau^{P/q_j}$ has order $q_j$. At a deleted group the power is 1.
For an unmodulated surviving group the factor of the column is
\[
          \left((\tau^{P/q_j})^{h u}\right)_{0\le u<\ell^e}.
\]
The $q_j$ vectors indexed by residues of $h$ are independent, by the
Vandermonde determinant on their first $q_j$ coordinates. Apply an
invertible change of basis within each surviving group sending these
vectors to distinct basis vectors.

For $h\ne h'$ the number of surviving groups where they agree is
at most $B/\log(1024B)$, since the product of the corresponding primes
divides $|h-h'|\le 2^B$. They therefore differ in more than
$2(d_0-1)$ surviving groups. Modulation changes fewer than $d_0$
tensor factors in either column. Hence after the basis change the
coordinate supports for distinct values of $h$ are disjoint.
For a common $h$ the columns are distinct characters times the same
nowhere-zero vector, so are independent. This proves full column
rank after specialization and thus over $F(T)$.

Form the finite matrix
\begin{equation}\label{eq:translation}
 C_{(x,Y),(h,\eta,b)}=\chi_{-\eta}(x)[Y=b+hZ(x)]
\end{equation}
with all output coordinates $Y$ in the stated enlarged interval.
A column relation, multiplied by $T^Y$ and summed over $Y$, would give
a relation in the preceding matrix with Laurent polynomial coefficients
$\sum_b c_{h,\eta,b}T^b$. Thus $C$ has full column rank over every such
$F$. The use of the enlarged interval ensures that no translate was lost.

We need surjectivity of $C^\top$ over $R$. Expand in the power basis
over $A$. For every prime dividing $M$, extending the residue field
to its algebraic closure splits the cyclotomic algebra into copies of
the field, one for each primitive image. Each copy has full row rank
by the argument just given. Hence the expanded matrix has full row
rank modulo every prime dividing $M$. It has a right inverse over $A$.
Indeed, the entries in the first row together with $M$ have gcd 1.
Euclidean column operations produce a unit pivot from this row. Clear
it, and repeat on the remaining matrix, which retains full row rank
at every residue prime. This procedure uses polynomial time in the
matrix dimensions and $\log(2M)$, without factoring $M$.
Solve $C^\top P=\ell^{k_0}([\eta=0][h=0])_{h,\eta,b}$.
Both dimensions are $2^{O(B+\log(2+L_0))}$, as claimed.
\end{proof}

The one-dimensional choice of $Z$ matters twice. A single
specialization works in all surviving groups for a given characteristic.
Later a table evaluation needs just one running sum, even when the
letters in a row come from many different older products.

\section{A Uniform Reduction of Frequency Support}\label{sec:uniformstep}
The support of a frequency is the set of input positions on which its
character depends. For example, the sign $(-1)^{x_1+x_3}$ depends on
positions 1 and 3. Our goal is to remove a fixed fraction of the
remaining positions in one step. The counter from
Section~\ref{sec:counter} lets us coordinate several such removals.

Write $X_W$ for an old product of at most $D$ bits, counted with
multiplicity. Write the incoming product as a sum of characters using
$[u_j=1]=\ell^{-1}\sum_{\lambda\in\F_\ell}\om^{\lambda(u_j-1)}$
and collect repeated coordinates in the frequency. Fix one such
frequency $f$, of weight $r=|\supp f|$.

\subsection{Probes and Integer Lifts}\label{sec:integerlifts}
We use only $\ell\in\{2,3\}$ throughout this section, as in
Section~\ref{sec:counter}. Put $s=32(\ell-1)e$. There is a full-row-rank matrix
$H\in\F_\ell^{e\times s}$ such that every nonzero row combination has
at least $s/8$ coordinates equal to $-1$~\cite[Lemma 3]{W}.
Indeed one may greedily choose $e$ independent words of length $32e$
whose span has minimum distance at least $8e$, since
\[
 \ell^{e-1}\sum_{i<8e}\binom{32e}{i}(\ell-1)^i<\ell^{32e}.
\]
For each column $v$, include one column $\lambda v$ in $H$ for
every $\lambda\in\F_\ell^\times$.
Each nonzero coordinate $z$ of an original row combination contributes
exactly one $-1$, from the multiplier $-z^{-1}$. Hence at least
$8e=s/(4(\ell-1))\ge s/8$ coordinates equal $-1$. The last inequality
is tight for $\ell=3$ and would fail for larger alphabets.

A group $C$ consists of $s$ distinct positions of $\supp f$.
Its logical digits are
\[
             x_C(\xi)=H\operatorname{diag}(f_C)\xi_C .
\]
A row uses $m_0$ disjoint groups and has width $S=m_0s=\Theta(B)$.
Pulling a nontrivial character on one group back to its physical
positions and multiplying by $\chi_f$ kills at least $s/8$ of these
positions. No position outside the chosen groups changes.

Fix a power of two $Q=2^q$. For every old label, every possible
group with a nonzero frequency pattern and every digit of that group,
apply~\eqref{eq:pad} in $\Z/Q\Z$ with probe the representative
$x_{C,r}(u)\in\{0,\ldots,\ell-1\}$. Groups use canonical order.
For $P_0$ scalar entries in this array take $Q>2P_0$.
Choose the least cut $c_*\in\{0,\ldots,2P_0\}$ avoiding
$b+1,b+2\bmod Q$ for every pad $b$. For $0\le z<Q$ put
$L_c(z)=z+Q[z<c]$. Since $X_\gamma$ is a bit and $\ell\le3$,
the integer shift $X_\gamma x_{C,r}(u)$ lies in $\{0,1,2\}$. Thus
\begin{equation}\label{eq:cut}
       L_{c_*}(v)=L_{c_*}(b)+X_\gamma x_{C,r}(u)
              \qquad\text{over }\Z .
\end{equation}
Indeed the interval of representatives $[c_*,c_*+Q)$ has no boundary
on the crossed steps. This is the positive-shift version of
\cite[Lemma 2]{W}. The old record computes the cut from its own pads.
The incoming record is given only the residues $v$. It computes
expressions for all candidate cuts, with the choice left to a dealer
coefficient. The old record keeps the $q$ raw bits of $b$ and
the flag $[b<c_*]$. The incoming record keeps the $q$ raw bits of $v$.
For a public candidate cut a guessed value of $v$ determines the
comparison, so it needs no extra list for each cut.

\subsection{Estimating an Entire Subword}
For a subword $W'$ of length at most $D$ in one row, define
$h=\sum_{\gamma\in W'}(1-X_\gamma)$ and
\[
 Y^c=\sum_{\gamma\in W'}\sum_{j,r'} A_{jr'}
                   (x_{jr'}(u)-L_c(v_{jr',\gamma})).
\]
Here $j$ indexes the groups of this row. For the honest cut we have
$Y^{c_*}=b'+hZ(x(u))$, where
$b'=-\sum_{\gamma,j,r'}A_{jr'}L_{c_*}(b_{jr',\gamma})$.
The latter is computed on the old side independently of the incoming
point. We use $L_0=4QD\sum A_{jr'}$ in Lemma~\ref{lem:counter},
extending the tables by zero where needed. The incoming expression
$P_{x(u)}(Y^c)$ at the correct cut thus agrees with the old expression
\[
         P_{x(\xi)}(b'+hZ(x(\xi)))\big|_{\xi=u}.
\]
By~\eqref{eq:counter} the latter function of $x$ equals
$X_{W'}+E(x)$, where all nonzero Fourier coefficients of $E$ involve
at least $d_0$ groups. This also holds for an empty word. In particular,
a row estimates a whole selected product in a single table lookup.

\subsection{From Rows to a Constant Fraction}
We give the details of the isolation and threshold step from
\cite[Lemmas 4--5 and Section 12]{W}. If $r<8S$ terminate by absorbing
$\chi_f(u)$ into the dealer factor. Otherwise use $m=\floor{r/S}$
disjoint rows. Write $b_m=\ceil{\log(2m)}$ and $l=mb_m$.
Pad the old word with marked constants 1 to a public length $D'\ge l$
and split its positions into $l$ consecutive groups of nearly equal
size. Let $g_i$ be their products.

There are $m$ lists of at most $4096b_m$ subsets of $[l]$ such that
every nonempty set meets some subset in exactly one element in at
least half the lists. For each dyadic $d\le l$ take
$\ceil{128(1+(d/m)\ceil{\log(4l/d)})}$ independent tests per list,
selecting each position independently with probability $1/(2d)$.
For $d\le |E|<2d$ the isolation probability is at least $1/8$.
There are at most $2^{m+4d\ceil{\log(4l/d)}}$ choices of $E$ and a
set of $\ceil{m/2}$ failing lists. The union bound, summed over $d$,
is less than one. Summing the test counts gives the stated length
using $\sum_d d\ceil{\log(4l/d)}\le10l$. Fix the incidence bits by
conditional expectation. For each partially specified test the
probability of one hit is obtained from the number of hits already
fixed and the number of undecided elements of $E$. The resulting
deterministic cost is $2^{O(l+m)}$.

With $a_0=\ceil{3m/4}$ set
\[
 F_j=\prod_{C\text{ in list }j}\left(1-|C|+\sum_{i\in C}g_i\right),
 \qquad
 T(Y)=\sum_{\substack{I\subseteq[m]\\|I|\ge a_0}}
                 \prod_{j\in I}Y_j\prod_{j\notin I}(1-Y_j).
\]
If every $g_i=1$ then every $F_j=1$. Otherwise at least half the
$F_j$ vanish, by isolation of the set of zero groups. In either
case $T(F)=X_W$. Every term of $T(F+E)-X_W$ uses errors from at
least $m/4$ distinct rows. In the second case every $I$ in the sum
contains at least $a_0-\floor{m/2}$ zero rows. In the first case
expand $1-T$ using the complementary sets $|I|<a_0$.

Expand each $F_j$ by choosing a constant or one group in each factor.
For a given choice take the concatenation of all selected groups
with multiplicity, ignoring marked constants. Apply the table to this
whole subword, and sum with the expansion weights. Multiplying
separate table values within one row could cancel their high frequencies.
The single lookup avoids this problem. The total number of visits to
old positions across all rows is at most
\begin{equation}\label{eq:visits}
                  4096mb_m\ceil{D'/l}\le8192D'.
\end{equation}
We will ensure the selected subwords have length at most $D$.

Apply $T$ to the incoming row expressions to obtain $P^c$, and to
the old expressions with variable $\xi$ to obtain $\widetilde P$.
By disjointness of row supports, the Fourier support of
$\chi_f(\xi)(X_W-\widetilde P(\xi))$ is contained in $\supp f$ in the
sense that every frequency vanishes outside it, and every weight is
at most
\[
          r-md_0s/32\le (1-d_0/(64m_0))r\le (1-\delta)r
\]
for an absolute $\delta>0$, say $1/2048$ for sufficiently large $B$.
Writing $C_\eta$ for these Fourier coefficients gives
\begin{equation}\label{eq:shrink}
 \chi_f(u)X_W=\sum_{c=0}^{2P_0}[c=c_*]\,\chi_f(u)P^c
       +\sum_{\substack{\supp\eta\subseteq\supp f\\
                         \wt(\eta)\le(1-\delta)r}}
                       \chi_\eta(u)C_\eta .
\end{equation}
The first summand exits to the incoming record. Only the second continues. Fourier inversion for $C_\eta$ is on the $r$ active
coordinates. The support assertion holds for the complete function
on genuine bits and pads. We omit the frequencies above the weight bound because their
coefficients vanish. We keep the constant term at $\eta=0$.
We then expand the retained coefficients into products of bits.

\section{Uniform Bounds and Local Evaluation}\label{sec:account}
We now count what must be in a key, then show how to evaluate it.
These are different tasks. A small description of a sum may still
require too much work if we enumerate its terms one at a time.

\subsection{Lengths and Public Parameters}
Use address blocks of length at most $J$, so $L=\ceil{w/J}$,
and at most $U=L2^J$ incoming labels. Include complementary bits
where required, increasing a list by at most a factor two. Write
$T_0=2048(J+2)+2$. There are at most $T_0$
active layers per incorporation.

To turn a retained coefficient into an old product, fix its Fourier
summation point $\xi$ and the choices in the row polynomials. During
each visit of a subword guess the original bit and the $q$ raw bits of
each pad in that row for this occurrence, together with the flag
$[b<c_*]$. Multiply by the corresponding literal indicators
$[X=\epsilon]$. The guesses give the integer summand in the row's
scalar argument. This keeps each comparison a single local label
even if the old product is incorporated again.

For an exit fix an assignment to the $r$ incoming bits, multiplying
by its indicators. At each visit guess the $q$ raw bits of the shifted
residues in the row, using $c$ as a public parameter for the comparison.
The exit expansion consists entirely of incoming labels. Summing the
indicators over guesses is exact since exactly one assignment matches.
Different visits to the same label retain separate positions.
Marked constants used for padding have no guesses. In particular,
the number of emitted positions per visit on either side is at most
$1+k_0(q+1)$. The signal $X_W$ in the residual can pass through unchanged.

Choose absolute constants $C_B,C_q$ sufficiently large and put
\begin{equation}\label{eq:widths}
 B=\ceil{C_B KJ\Lambda},\quad q=\ceil{C_q KJ^2\Lambda},
 \quad D=2^B,\quad Q=2^q.
\end{equation}
Take $B$ above the fixed threshold in Lemma~\ref{lem:counter}.
An initial public length $D'_0=16(w+1)^2$ covers all initial products
and all $l$ above. At each layer multiply the public length cap by
$2^{16}(1+k_0(q+1))$. This covers~\eqref{eq:visits}, the incoming
assignment indicators, and the signal. Use the enlarged cap for the
next incorporation even if a path exits early. The final cap and
all selected subword lengths are at most $D$, since
\begin{equation}\label{eq:bootstrap}
 \log D'_{\rm final}
 \le O(J)+KT_0\,O(1+\log B+\log(q+1)).
\end{equation}

If $X$ is the total number of labels in all records, the sum of
all scalar array lengths in a layer is bounded by $X$ times
\[
           e\binom{2U}{s}(\ell-1)^s\le 2^{O(J\log(2B))}.
\]
We allocate separate arrays for all possible old owners and use the
same incoming list within an incorporation. Add raw bits, flags on
the old side, and literal complements. Hence $\log X$ grows per layer
by at most $O(1+J\log(2B)+\log(q+1))$. Initially it is
$O(J+\log(2K))$. These bounds ensure $2P_0<Q$ in every array.
For clarity, one may take $C_B=C_q=C$ in~\eqref{eq:widths}.
The right side of~\eqref{eq:bootstrap} is bounded by
$O((1+\log C)KJ\Lambda)$, and the bound for $\log(2P_0+1)$
is $O((1+\log C)KJ^2\Lambda)$ with absolute constants. One fixed
large $C$ suffices. All caps are decided before sampling.

A dealer index in one incorporation is a cut candidate with its
owner and layer, or a character on fewer than $8S$ positions of
the incoming list, or the constant 1. Its logarithmic count is at
most $O(q+\log(KT_0)+BJ)=O(KJ^2\Lambda)$.
Taking the product over incorporations gives logarithmic count
$O(\calU)$. The same bound covers constructing all arrays and
computing all dealer factors. Lemma~\ref{lem:holders} and the
rank-two projection prove the uniform key and generation bounds.

\subsection{Summing the Guesses}
We group partial computations by the integer totals they produce.
For example, two choices that add 2 and 3 to a row, respectively,
have the same combined effect as choices that add 1 and 4. Once the
labels required by the surrounding computation are fixed, the table
needs only the total 5. This is the reason for using one counter.

We now prove the evaluation bound of Theorem~\ref{thm:uniform}.
A formal path fixes a summand of~\eqref{eq:start}, the characters,
the choices of exit or continuation, the Fourier summation points
or incoming assignments, and the choices of rows and groups in
the polynomial expansions. It fixes the candidate cut on an exit.
It does not fix the bit guesses in a visit. Order all positions
by a public rule and retain all occurrences. Padding is determined
by positions alone. In particular, no choice of a group depends on
the name or the value of a bit produced by an earlier guess.

At each active weight $r$, the logarithm of the number of choices
apart from cut indices is
\[
             O(r+m\log^2(2m))=O(rJ).
\]
Indeed $m\le r/S$, $\log(2m)=O(J)$ and $S=\Omega(J)$.
The isolation lists can also be constructed within this bound.
The active weights sum to $O(KL)$, as a consequence of geometric
decrease. Each incorporation chooses a cut at most once.
Including the $2^{O(Kw)}$ initial summands, the number of paths is
at most $2^{O(Kw+\calU)}$.

On a path create a vertex for every bit occurrence at every layer.
The bit guesses emitted in one visit are its children. Several visits
to one occurrence give it several sets of children. A copied occurrence
has one child. Incoming assignment indicators are new roots.
Thus the graph of occurrences is a forest. Each row lookup contributes
one additional integer coordinate to a vector of sums. If there are
$R_*$ such lookups, then
\begin{equation}\label{eq:states}
 R_*\le\sum_{\text{active layers}}r/S=O(KL/B).
\end{equation}
A visit contributes only to the coordinate of its own row. The
sum of the absolute values of the contributions in any one coordinate
is at most $4QD\sum A_{jr'}=L_0$, for either type of expression and
for all assignments, including inconsistent guesses.

For precision, at a vertex with label $\gamma$ keep a table indexed
by the entire vector of partial sums. For a visit, sum over its
possible guesses. For each guess take the convolution of the tables
of its children at the indicated labels and translate this convolution
by the integer contribution of the guess. Multiply the tables of
different visits by convolution \emph{at the same parent label}.
With no children a retained final bit contributes its local value
at vector zero. A discarded bit contributes 1 there. Copies just
pass the child's table. Convolve the resulting root tables. For each
final vector multiply by the product of the row table values at
its coordinates, and sum with all public scalar weights.
This is the distributive law applied to the expansion over bit
guesses. At each stage the only inputs read in a nonconstant leaf
belong to the final owner. Earlier labels are names used to compute
the indices of their children. A local evaluator never reads another
record. The common-parent convention is the one used for linear
substitutions in~\cite[Lemma 6.1]{Z2}.

Explicitly, let $V_x(\gamma)$ denote the vector-indexed table at a
nonleaf position $x$ with a fixed parent label $\gamma$. Write $*$
for convolution, $\delta_v$ for mass one at vector $v$, $A_x$ for the
visits to $x$, and $C_a$ for the children of visit $a$. Then
\[
 V_x(\gamma)=\mathop{*}_{a\in A_x}
       \left(\sum_{\epsilon}
         \delta_{v_a(\epsilon)}*
         \mathop{*}_{z\in C_a} V_z(\gamma_z(\gamma,\epsilon))\right).
\]
Here $v_a$ is the contribution to the row sum, and $\gamma_z$ includes
the choice of a bit or its complement. In particular, summing separately
over the parent label inside different visits would give an incorrect
recurrence.

The logarithm of the state count is
\[
 O(R_*(B+q))=O(KLJ)=O(Kw).
\]
Even quadratic-time convolution in the number of states suffices.
One visit has at most $2^{1+k_0(q+1)}$ assignments. Instead of
enumerating them jointly, process the raw residues one at a time
by convolution, with at most $2^{q+1}$ choices for a residue and flag.
In an old visit fix the bit $X_\gamma$ once before processing the
residues. Its contribution to the deficit is then fixed, and every
remaining integer summand is additive in the separate lifted pads.
In an incoming visit the assigned digits are already fixed.
This separation is necessary for the stated parameter dependence.
There are $2^{O(B+\log(KT_0))}$ vertices and $2^{O(q)}$ label names.
Construction of the scalar tables costs $2^{O(B+q)}\poly(g)$
by Lemma~\ref{lem:counter}. All arithmetic on $R$ has bit cost
polynomial in $g$. This proves the claimed evaluation bound.

\section{A Prime-Field Product Formula}\label{sec:field}
This section starts a second construction. The symbol $\F_p$ denotes
arithmetic modulo a prime $p$, where every nonzero element has an
inverse. The goal is to put most of a product into a polynomial that
the incoming record can evaluate. We allow a remainder, provided every
term in it uses fewer incoming bits. Lemma~\ref{lem:pass} states the
result used in the next section.

We next work over $\F_p$ for an arbitrary prime $p$. The old bits
are $g_1,\ldots,g_d$, the incoming bits are $u_1,\ldots,u_s$, and
$v_{ji}=b_{ji}+u_jg_i$. Write $G_*=\prod_i g_i$ and $U=\prod_j u_j$.
We seek a public polynomial $P(u,v)$ whose residual
$G_*U-P(u,b+ug^\top)$ omits many incoming bits after multilinear
reduction. Let $\digits_p(m)$ be the sum of the base-$p$ digits of $m$.

\subsection{Interpolation with a Flag}
A linear form takes a vector to a weighted sum of its coordinates.
The space of all such forms is the dual space $V^*$. A complete flag is
a nested list of subspaces of dimensions $0,1,\ldots,m$. For example,
one can allow the first coordinate, then the first two, and so on.
We use this list to measure how far the forms extend into the coordinates.

The following version of the flag argument of
\cite[Section 6.4]{R} works over any prime field.
For an $m$-dimensional space $V$ over $\F_p$ take a complete flag
$0=E_0\subset\cdots\subset E_m=V^*$.
For a tuple $\rho$ of linear forms put
\[
 \lambda=4/3,\qquad
 B_\rho=\max_j\lambda^j\#\{i:\rho_i\notin E_j\}.
\]
\begin{lemma}\label{lem:flag}
On the space of functions $f(x;\rho)$ polynomial of total coordinate
degree at most $k$ in $x$ and separately linear in the forms, suppose
$\lambda^m\ge256^k B_\rho$. Evaluation at $(x;\rho)$ is an $\F_p$-linear
combination of evaluations at $(t;\sigma)$ with at most $k$ indices
$i$ for which $\sigma_i(t)\ne0$.
\end{lemma}
\begin{proof}
Use induction on $k$. When $k=0$ take $t=0$. An empty tuple or zero
profile is immediate. Denote evaluation by $\mathrm{ev}$ and subtract
$\mathrm{ev}(0;\rho)$ from $\mathrm{ev}(x;\rho)$. We split a difference
$\mathrm{ev}(x;\sigma)-\mathrm{ev}(y;\sigma)$ of direction $w_0=y-x$
according to its number $U_0$ of active slots, those with
$\sigma_i(w_0)\ne0$. Use $B=B_\rho$ throughout the splitting tree.
When $U_0\ge2$ set
\[
 D=\ceil{(U_0-1)/4},\quad A_0=\floor{(U_0-1)/8},\quad U'=U_0-D,
 \qquad j=\ceil{\log_\lambda(8B/(U_0-1))}.
\]
We verify below that $j<m$ and at most $A_0$ forms lie outside $E_j$.
Pick $v\in E_j^\perp\setminus E_{j+1}^\perp$ and $\mu\in E_{j+1}$
with $\mu(v)=1$. Subtract a multiple of an active form in $E_j$
to make $\mu(w_0)=0$. Select $r=2D+A_0-1$ active slots. The integer
inequality $3D+2A_0\le U_0+1$ gives
$D+A_0\le r\le U'-A_0$. Replace the selected forms by
\[
                   \sigma_i+z_i\sigma_i(w_0)\mu .
\]
The resulting difference is multilinear in the Boolean $z_i$.
Its value at zero is a linear combination of its coefficients of
degree at least $D$ and its values at points of weight at least
$D+A_0$. Indeed remove the high coefficients, writing $L$ for the
remaining polynomial. Boolean inversion on weights below $D$
recovers $L(\mathbf 1-z)$, and hence $L(0)$. The points needed have
weight at least $r-D+1=D+A_0$ before complementation.

A high coefficient replaces at least $D$ active slots by multiples
of $\mu$, reducing the count to at most $U'$. For a point value split
the difference at $x+v$. At most $A_0+|z|$ slots detect $v$.
On the direction $w_0-v$ the modified value is
$(1-z_i)\sigma_i(w_0)-\sigma_i(v)$, so at most $A_0+U_0-|z|$
slots detect it. Both counts are at most $U'$. The factor
$\sigma_i(w_0)$ in the replacement accounts for arbitrary nonzero
values in odd characteristic.

On each path $U'-1\le(U_0-1)/\lambda$, so levels $j$ strictly
increase. Initially $U_0\le B$ and $8B\le\lambda^m/32$. Hence
$1\le j<m$ whenever a split is needed. All prior changes used
forms in the current $E_j$, so the number outside is at most
$B\lambda^{-j}\le(U_0-1)/8$. For any level $i$ only splits with
$j\ge i$ can increase the number outside $E_i$. A split changes at
most $U_0\le16\lambda B\lambda^{-j}$ slots. The leaf profile is bounded
by $128B$, since
$B\lambda^{-i}+16\lambda B\sum_{j\ge i}\lambda^{-j}<128B\lambda^{-i}$.

At a leaf of nonzero direction freeze the at most one active slot.
The remaining forms are in $w_0^\perp$, the dual of
$\bar V=V/\langle w_0\rangle$. At level $i$ take $E_i$ if it lies
in $w_0^\perp$ and $E_{i+1}\cap w_0^\perp$ otherwise.
These spaces have dimension $i$, are nested, and contain
$E_i\cap w_0^\perp$. Choose an affine section $s_0$ through $x$.
The difference
$f(s_0(z);\tau)-f(s_0(z)+w_0;\tau)$ with the frozen slot suppressed
has degree at most $k-1$ by cancellation of the top homogeneous part.
Since $256^{k-1}128B\le\lambda^{m-1}$, induction on $\bar V$ applies.
Lift the two evaluations with this section. The remaining forms agree
at the two lifts, and the frozen slot adds at most one detection.
A zero direction contributes zero. The section ensures that we never
assume invariance of a difference under a change of representative.
\end{proof}

\subsection{The Digit-Sum Condition}
The number $\digits_p(m)$ measures how many powers of $p$ we need
to add to get $m$ when repetitions are allowed and we use as few
summands as possible. For example, $13=8+4+1$ gives $\digits_2(13)=3$.
Carries can decrease this count. In characteristic $p$, raising a sum
to the $p$th power raises its terms separately. This is why base-$p$
digits enter the following expansion.

\begin{lemma}\label{lem:row}
For $d,h\ge1$ let $m_0$ be the smallest
positive integer with $(4/3)^{m_0}\ge256^{h-1}d$. There is a polynomial
$R_0\in\F_p[Z_1,\ldots,Z_d]$ of degree below $p^{8h}(1+dp^{m_0})$
such that for all $g\in\F_p^d$,
\begin{equation}\label{eq:row}
 R_0(g+Z)=\prod_i g_i+\sum_{\nu\ne0}\kappa_\nu(g)Z^\nu,\qquad
 \kappa_\nu(g)\ne0\ \Longrightarrow\ \digits_p(|\nu|)\ge h
 \quad(\nu\ne0).
\end{equation}
Every monomial $Z^\alpha$ of $R_0$ satisfies
$\sum_i\digits_p(\alpha_i)\le d+8(p-1)h$.
\end{lemma}
\begin{proof}
Take $V=\F_{p^{m_0}}$, $x=1$ and all $d$ forms equal to a form $\phi$
with $\phi(1)=1$ and $E_1=\langle\phi\rangle$. The profile is $d$.
Apply Lemma~\ref{lem:flag} with $k=h-1$. For each evaluation
$(t;\sigma)$ write $\sigma_i(z)=\Tr(\widehat\sigma_i z)$ by
nondegeneracy of the trace pairing. Indeed the trace polynomial is
nonzero of degree less than $|V|$, and multiplication by any nonzero
scalar permutes $V$.

As in~\cite[Section 6.3]{R}, weight words with one letter per slot.
A blank has weight $\sigma_i(t)$. A letter $c=p^j$, $0\le j<m_0$,
has weight $(\widehat\sigma_i\cdot(1-t))^c$. Multiply the weights across
slots and combine the evaluations with the interpolation coefficients.
The sum of all choices at a slot is $\sigma_i(1)$. The combined mass
is 1 and a nonzero word has fewer than $h$ blanks. Prescribe nonblank
letters $c_i$ on a nonempty set $I$ and sum over all other choices.
Before interpolation the resulting expression is
\[
 (1-t)^{C}\prod_{i\in I}\widehat\sigma_i^{c_i}
                   \prod_{i\notin I}\sigma_i(1),\qquad C=\sum_{i\in I}c_i .
\]
It is separately linear in the forms and has coordinate degree at most
$\digits_p(C)$ in $t$, by the Frobenius map. When $\digits_p(C)<h$,
interpolation gives zero by evaluation at 1. These statements apply
coordinatewise to extension-valued expressions. Project the word
weights linearly to $\F_p$, fixing 1.

For the blank set $I_0$ use a linear code from $\F_p^{I_0}$ to
$\F_p^{8h}$ of distance at least $2h-1$, with matrix $C_0$.
It exists by greedy selection of a basis, since
\[
 p^{h-1}\sum_{i<2h}\binom{8h}{i}(p-1)^i<p^{8h}.
\]
For example the ratio is bounded by
$p^{-1}(2^{8H_2(1/4)}(p-1)^2/p^7)^h<1$ using binary entropy $H_2$.
On each radius-$(h-1)$ ball around $C_0 b$ specify the value
$\prod_{i\in I_0} b_i$, and zero elsewhere. Represent this function
by the reduced polynomial of degree at most $p-1$ in each variable.
After translation by a codeword every nonconstant monomial involves at
least $h$ coordinates. This follows by restricting to any $h-1$
coordinates and using uniqueness of reduced representation.

In coordinate $j$, $0\le j<8h$, substitute
$\sum_{i\in I_0}(C_0)_{ji}Z_i^{p^j}$. Denote the resulting polynomial
by $M_{I_0}$, taking 1 for the empty set. For a shift by $g$ the
center of the substitution is the codeword of $g_{I_0}$.
There are at most $p-1$ copies of any digit place, so the positive
terms have total digit sum at least $h$ and total degree below $p^{8h}$.
Take the weighted sum over words of
\[
                     M_{I_0}\prod_{i\notin I_0} Z_i^{p^{8h}c_i}.
\]
The high and low digit positions are disjoint. For a positive
shifted monomial of digit sum less than $h$ the blank part must have
contributed its constant term. The remaining coefficient is the
prescribed-letter sum above times $\prod_{i\notin I}g_i$, hence zero.
The constant term is correct by total mass one. Counting the digit
places used in the construction proves both degree bounds.
\end{proof}

\subsection{Polarization and Homogenization}
We now turn the digit condition into a bound on the number of incoming
bits in the remainder. Polarization expresses a product using powers
of sums. Homogenization makes terms have a common total degree by
multiplying them by suitable powers of an extra variable.

\begin{lemma}\label{lem:pass}
Let $C_p=40(p-1)$. For $s\ge C_p(h+\ceil{\log(2d)})$ and $h,d\ge1$
there is a polynomial $P(u,v)$ over $\F_p$ of $u$-degree at most $s$
and $v$-degree at most $d+8(p-1)h$ for which
\begin{equation}\label{eq:accuracy}
        \deg_u\big(G_* U-P(u,b+ug^\top)\big)\le s-h
\end{equation}
on the Boolean cube, for every Boolean $g$ and every matrix $b$ over
$\F_p$. Degree on the cube refers to the unique multilinear representative.
The polynomial can be listed in $2^{O((d+s)\log(2ps))}$ bit operations.
\end{lemma}
\begin{proof}
Take $m=8h+m_0+\ceil{\log(2d)}+2$, $Q=p^m-1$ and $s_0=(p-1)m$.
Then $Q>\deg R_0$ and $s_0\le s$, since
$m_0\le20h+3\ceil{\log(2d)}$. First use $s_0$ bits in $m$ groups
of $p-1$ each. For one group,
\[
 \prod_{j=1}^{p-1}u_j=\frac{1}{(p-1)!}
 \sum_{I\subseteq[p-1]}(-1)^{p-1-|I|}
                      \left(\sum_{j\in I}u_j\right)^{p-1}.
\]
Each power tests nonzero values. The product on the first $s_0$
positions is a linear combination of tests $[L(u)=\eta]$ for $m$
linear forms and $\eta\in(\F_p^\times)^m$. In a basis of $\F_{p^m}$
encode $L(u)-\eta$ as $\zeta=\sum_j c_j u_j-\eta_0$.
The test is $1-\zeta^Q$. Set
$V_i=\sum_j c_j v_{ji}=\zeta g_i+\rho_i$, where
$\rho_i=\eta_0g_i+\sum_j c_j b_{ji}$.
Writing $R_0=\sum_\alpha R_\alpha Z^\alpha$, homogenization gives
\begin{equation}\label{eq:hom}
 H=\sum_\alpha R_\alpha\zeta^{Q-|\alpha|}V^\alpha
     =G_*\zeta^Q+\sum_{\nu\ne0}\kappa_\nu(g)
                               \zeta^{Q-|\nu|}\rho^\nu .
\end{equation}
The identity follows by expansion, including at $\zeta=0$.
Use $-\pi(H)$ for this test with a linear projection fixing 1.
The residual is $G_*$ plus the projection of the remaining terms.
Since $Q$ has all digits equal to $p-1$,
$\digits_p(Q-|\nu|)=s_0-\digits_p(|\nu|)$.
Each Frobenius power of $\zeta$ is affine in the input bits.
This proves the accuracy after taking the stated linear combination
and multiplying by the product of unused positions.
Expand Frobenius powers of each $V_i$ as linear forms on base-field
inputs as well. The last assertion of Lemma~\ref{lem:row} gives the
$v$-degree bound, and the $\zeta$ factors and padding give the
$u$-degree bound.

For construction, solve the linear equations~\eqref{eq:row} directly.
Use all candidate monomials of total degree below $Q$ with digit
budget $D_0=d+8(p-1)h$. Their number is at most
$\binom{dm+D_0}{D_0}\le [\mathrm e(1+m)]^{D_0}$.
The exponents of terms after translation use only subdigits of the
original exponents, by Frobenius expansion. The same list therefore
suffices for all constraints at $p^d$ centers. Gaussian elimination,
trial division to construct the field, the at most $2^{O(s)}$
polarization choices and expansion of the linear factors all fit
the stated time.
\end{proof}

\section{Prime Powers and an Explicit Bit Count}\label{sec:prime}
A term that disappears modulo $p$ can reappear modulo $p^a$.
For example, $2$ vanishes modulo $2$ but survives modulo $4$.
A second factor of 2 makes the term vanish modulo 4 as well.
We use this observation to count how often a term can fail to shrink.

Fix one primary component, put $a=a_p$, $A=\Z/p^a\Z$ and
$b_p=\ceil{a\log p}$. Use the mask~\eqref{eq:pad} with a single
incoming bit as probe. For $s\ge16C_p\ceil{\log(2d)}$ take
$h=\floor{s/(8C_p)}$ in Lemma~\ref{lem:pass}. Lift the coefficients
of the \emph{expanded base-field polynomial} $P$ to integers and
reduce in $A$, obtaining $\widetilde P$. No use of Frobenius is
made over $A$.

\begin{lemma}[Divisibility of the residual]\label{lem:valuation}
The exact decomposition
\[
       G_*U=\widetilde P(u,v)+
        \big(G_*U-\widetilde P(u,b+ug^\top)\big)
\]
has the following properties. The first term expands into incoming
products of at most $d+2s$ bits. The parenthesis expands into terms
$c\,X_{W'}u_S$ with $|W'|\le d+2s$, $S\subseteq[s]$, and
\begin{equation}\label{eq:divisibility}
             |S|>s-h\quad\Longrightarrow\quad c\in pA .
\end{equation}
All coefficients and label indices in these expansions are public.
\end{lemma}
\begin{proof}
For the first term write each shifted residue as a linear combination
of its bits. For the second term first substitute the exact expression
$b+ug^\top$ in the ring. Write each pad $b_{ji}$ as a sum of its
$b_p$ bits times powers of 2. Reduce powers of Boolean variables to
one copy and collect like terms. For any $S$ in~\eqref{eq:divisibility},
the coefficient of $u_S$ vanishes modulo $p$ as a function of all old
bits and pad bits by~\eqref{eq:accuracy}. Every bit assignment,
including an unused encoding, reduces to some residue modulo $p$.
Boolean inversion therefore makes each multilinear coefficient zero
modulo $p$. The degree bounds follow from $8(p-1)h\le s$ and the
fact that each $v$ occurrence emits at most one old bit or pad bit.
We may prove the formal identity with independent occurrences before
identifying any repeated labels and pad entries.
\end{proof}

\newpage
\begin{theorem}[Finite primary bound]\label{thm:finite}
Define the integers
\begin{equation}\label{eq:schedule}
 \begin{aligned}
 T_p&=16C_p(J+1),&
 R_p&=(K-1)T_p+a-1,\\
 D'_p&=w(1+2R_p),&
 H_p&=16C_p\ceil{\log(2D'_p)},\qquad H'_p=\min(w,H_p).
 \end{aligned}
\end{equation}
A sufficient number of bits per physical key for $G_p$ is
\begin{equation}\label{eq:finite}
 \boxed{\quad
  2Kw\,2^{R_p+K+1}(1+4wb_p)^{R_p}
       +K g_p(1+2w)^{(K-1)H'_p} .\quad}
\end{equation}
An alternative is the elementary bound $Ng_p$. The direct expansion
for~\eqref{eq:finite} has evaluation time at most
\[
  2^{O(Kw+\calP_p+R_p(D'_p+w)\log(2pwb_p))}\poly(g_p).
\]
\end{theorem}
\begin{proof}
Use one-bit blocks in~\eqref{eq:start}, with $2w$ literal labels in
each initial record. At an incorporation the incoming length is at
most $w$. For $s>H_p$ use Lemma~\ref{lem:valuation}, exiting on its
first term. For $s\le H_p$ move the remaining product to the dealer.
If $d=0$, exit with the incoming product directly. Every continuing
term either reduces $s$ by a factor at most $1-1/(16C_p)$ or acquires
an extra factor $p$ in its public coefficient. The former can happen
at most $T_p$ times in one incorporation. The latter can happen at most
$a-1$ times on a nonzero path \emph{in all incorporations together}.
Open the expansions as a sum over paths and retain this count on each
path before any addition of different paths. The initial old length
$w$ increases by at most $2w$ per application, so a first violation
of $D'_p$ is impossible and the accuracy condition is always met.

To realize the shared budget without any secret-dependent scheduling,
preallocate a binary tree of public instructions. One symbol performs
a layer at the current incoming record for every possible old owner.
The other advances to the next incoming record. Allow at most $R_p$
layers and $K-1$ advances. A path exiting in a layer uses the advance
immediately afterwards. The incoming data for a pass are always the
original labels of that record. Every child extends a copy of the
parent's records using fresh independent pads, also on branches
unused at a particular $y$. Section~\ref{sec:privacy} applies to this
tree in any order respecting ancestry. This construction lets the
same total budget cover every distribution of the exceptional layers.

At a layer each eligible old label pairs with at most $2w$ incoming
labels, producing two $b_p$-bit strings per pair. The total stored
length at a node therefore grows by at most $1+4wb_p$. Advances
do not increase it. There are fewer than $2^{R_p+K+1}$ nodes, so
even storing a full copy at each costs at most the first term in
\eqref{eq:finite}. Label indices and the tree layout are public.

The terminal dealer product in one incorporation is a word of at
most $H'_p$ initial literals, or 1 on an exit. It refers to the same
original record on every branch of the public tree. Thus its value
depends only on the word and the incorporation number. The path
through the tree belongs to the public expansion, and need not be
included in the dealer index. Pad the word with a distinguished
constant to length $H'_p$. Taking the product of the resulting
index sets and applying Lemma~\ref{lem:holders} proves the second
term. Full additive sharing of the point vector gives $Ng_p$.

The time bound follows by~\eqref{eq:start}, Lemma~\ref{lem:pass} and
at most $(2+b_p)^{O(d+s)}$ choices in the bit expansions of a layer.
The last exponent in~\eqref{eq:finite} is $O(KpD_p J)$ and
$R_p=O(KpJ+a)$. Thus~\eqref{eq:finite} is bounded by
$g_p2^{O(\calP_p)}$. Choosing the shorter construction for each
component and concatenating independent keys proves~\eqref{eq:hybrid}.
\end{proof}

\begin{remark}
The privacy argument requires a fresh sharing of $\beta_p c_{i,z}$
as a group element for each decoder index. The record arithmetic
can be reused across all cyclic coordinates of $G_p$. The factor
$g_p$ multiplies just the second term of~\eqref{eq:finite}.
The displayed bit counts are sufficient bounds and can be much
larger than $Ng_p$ at modest sizes.
\end{remark}

\section{Faster Evaluation for Primary Components}\label{sec:fast}
The direct expansion starts by guessing an entire address for every
record. Even the first sum can be too large. We first solve smaller
equality tests on blocks. We then multiply the answers and expand the
individual bits only for blocks that still occur after several reductions.
Throughout this section the prime $p$ is fixed.

\begin{lemma}[Ordered groups]\label{lem:ordered}
For $s\ge16C_p l$ with $l=\ceil{\log(2d)}$ and
$h=\floor{s/(8C_p)}$, the polynomial of accuracy $h$ can be
replaced by one with $v$-degree $d+O_p(s)$ and $u$-degree at most $s$
that can be listed in time
\begin{equation}\label{eq:listtime}
            2^{O_p(d\log(2+l)+s\log(2+s))}.
\end{equation}
\end{lemma}
\begin{proof}
Use the ordered composition of~\cite[Lemma 2.1]{Z2} with signed
differences. Split the old positions into
$r=\min(d,\floor{s/(8C_p l)})$ groups of nearly equal sizes $d_i$.
For $q\ge1$ take the formula $F_{i,q}$ from Lemma~\ref{lem:pass}
on $m_i(q)=C_p(q+l)$ consecutive positions. Set $F_{i,0}=0$.
For $e_i\ge0$ use $m_i(e_i+1)$ positions for the difference
$F_{i,e_i+1}-F_{i,e_i}$, padding the shorter formula on the right
by the product of the extra incoming bits. Use the same masks on
the common prefix. Take
\[
 \sum_{e_1+\cdots+e_r<h}
    \left(\prod_{i=1}^r (F_{i,e_i+1}-F_{i,e_i})\right) U_{\rm tail}.
\]
In each summand assign positions from left to right and multiply by
the product on all unused positions. The total allocation is at most
$C_p(h+r(1+l))\le s$.

After substitution a difference omits at least $e_i$ incoming
positions in every monomial. The statement for $e_i=0$ is vacuous.
Fix $e_1$. Induction on the number of groups gives accuracy $h-e_1$
for the suffix, with an empty suffix equal to the tail product.
Its error times the first difference omits at least $h$ positions
since the intervals are disjoint. Replace the suffix by its leading
product. The first differences now have common right padding when
equal precisions are compared. Summation telescopes to $F_{1,h}$
with the remaining old factors and padding. This proves the accuracy.
The $v$-degree is at most $d+8(p-1)(h+r)$.

Write $m_i=m_i(e_i+1)$. Since $d_i\le2d/r$, concavity gives
$\sum_i d_i\log(2+m_i)\le2d\log(2+s/r)$.
When $r<d$, $s/r=O_p(l)$. When $r=d$ the bound is absorbed by
$O(s\log(2+s))$. The remaining cost of Lemma~\ref{lem:pass}
and the $2^{O(s)}$ possible index tuples give~\eqref{eq:listtime}.
\end{proof}

\begin{proposition}\label{prop:fast}
Fix $t,p$ and a constant $C>0$. For $1\le a\le CJ$ and the
component $G_p$ of exponent $p^a$, there is a construction with
key length $g_p2^{O_{t,p,C}(J^2)}$ and expected generation time
$2^{O_{t,p,C}(J^2)}\poly(g_p)$. The logarithm of the point-evaluation
time, apart from a factor polynomial in $g_p$, is at most
\begin{equation}\label{eq:fast}
 O_{t,p,C}\left(
 J^2+w\,\frac{a\big(a+(\log(2J))^2\log(2+\log(2J))\big)\log(2J)}{J}
                    \right).
\end{equation}
\end{proposition}
\begin{proof}
Put $j=\ceil{\log(2J)}$, $E=a+j^2\ceil{\log(2+j)}$,
$B'=\ceil{J^2/E}$ and $L'=\ceil{w/B'}$. It suffices to work for
large $w$, since the remaining instances can use the point vector.
Split the address into $L'$ blocks of at most $B'$ bits. Apply the
virtual part of Theorem~\ref{thm:uniform} independently to equality
in each block, projecting to $A=\Z/p^a\Z$. Share each projected
decoder coefficient additively among \emph{all} $K$ virtual records.
Any $K-1$ views jointly hide the block address by the same conditioning
argument as in Lemma~\ref{lem:holders}.

Each record for one block, including those coefficient shares, has
length bounded by a public $b$ with
\begin{equation}\label{eq:innerlen}
 \log(2b)=O_{t,p,C}\big((\log(2J))^2\log(2+\log(2J))\big).
\end{equation}
Indeed the inner value of $J$ is $O(\log(2J))$, and each scalar
occupies $O_p(a)$ bits. The inner local answers at all addresses can
be tabulated during generation in $2^{O_{t,p,C}(B')}$ time per
block, by the evaluation bound of Theorem~\ref{thm:uniform}.
Use the same algorithm on arbitrary $b$-bit strings, returning zero
for malformed encodings. No test for membership in the support of
the generator is needed.

Multiply the block identities. Expand the decoder coefficient as
the sum of its virtual shares and write each scalar by its bits.
Each summand per block uses at most one local answer bit and one
coefficient-share bit, possibly with different owners. The logarithm
of the number of starting products is $O_{t,p,C}(L'\log(2b))$,
enlarging $b$ by a polynomial factor if necessary. The long list
at one record contains these bits for every block input, with
logarithmic length $O_{t,p,C}(B')$. A product has at most $2L'$
incoming bits per record.

\emph{Layer counts.}
Theorem~\ref{thm:finite} shares a single allowance of $a-1$ exceptional
layers among all incorporations. Here $t$ and hence $K$ are fixed.
We can reserve $a-1$ extra layers for each of the two lists in each
of the $K-1$ incorporations. This adds at most $2(K-1)(a-1)$ layers
to the schedule. The dealer prepares the arrays in this fixed order,
so there is no need for the binary tree of public instructions.
A term that exits early skips the unused layers. A nonzero path
still has at most $a-1$ actual exceptions in total, since the
coefficient gains a factor $p$ at each exception.

Apply Lemmas~\ref{lem:ordered} and~\ref{lem:valuation} for
$O_p(a+\log(2b))$ layers on the long list. Pause a term once its
incoming length is at most $H=16C_p(2J+1)$. On the ordinary layers
the length decreases geometrically from at most $2L'$ to at most
$L'/b$. Paused terms also meet this bound since
$H=o(L'/b)$ by~\eqref{eq:innerlen}. Indeed, $\log b=o(J)$,
$\log H=O_p(\log J)$ and $\log L'=J-O(\log J)$.

\emph{Switching lists.}
Let $S$ be the blocks used by the remaining incoming product.
Each of its at most $L'/b$ labels depends on one block, so
$h=|S|\le L'/b$ and $hb\le L'$. For $i\in S$, let $z_i$ be its $b$-bit string and
$P_i(z_i)$ the product of all its surviving labels, including repeats.
Tabulate $P_i$ on all $2^b$ strings. We use the identity
\[
 \prod_{i\in S}P_i(z_i)=
 \sum_{\sigma\in(\{0,1\}^b)^S}
 \left(\prod_{i\in S} P_i(\sigma_i)\right)
 \prod_{i\in S}\prod_{j=1}^b[z_{i,j}=\sigma_{i,j}].
\]
The indicators select exactly the assignment with $\sigma_i=z_i$
for all $i$.
The expansion has $2^{hb}\le 2^{L'}$ assignments and uses at most
$L'$ short bits per product, including complements. The coefficients
depend only on the public term and the hypothetical strings.
No assignment is sent.

The short list has at most $2L'b$ labels. Another $O_p(a+J)$
layers reduce the length to $H$. Terminate as in the direct construction.
The logarithm of the record length is bounded by
\[
 O_{t,p,C}\big((a+\log(2b))B'+(a+J)J\big)=O_{t,p,C}(J^2).
\]
In particular, the extra layers contribute $O_{t,p,C}(a(B'+J))$
to this logarithm. This is $O_{t,p,C}(J^2)$ since $E\ge a$ and
$a\le CJ$. The terminal words also cost $O_{t,p,C}(J^2)$ in the logarithm.
All padding, table sizes and layer counts here are public.

\emph{Evaluation cost.}
The tables for hypothetical strings are built during evaluation.
For $h>0$ the $h$ tables together cost at most
$h\,2^b\,2^{O_{t,p,C}(B')}$ operations by the inner evaluation bound.
This covers multiplying up to $L'$ labels per block, since
$E=O_C(J)$ gives $\log L'=O_C(B')$. For large $w$, we have $b\le L'/H\le L'$
and $B'\le J^2=o(L')$ since $L'\ge w/J^2$. Thus the logarithmic
cost is $O_{t,p,C}(\log L'+b+B')=O_{t,p,C}(L')$. There are at most
$K-1$ switches along a path, so the $O_{t,p,C}(L')$ term for joint
assignments covers all these tables. If $h=0$ no table is needed.

On a path the active incoming lengths sum to $O_{t,p}(aL')$
by geometric decrease and at most $a-1$ actual exceptions. Each step
increases the old length by $O_p(s)$, giving $d=O_{t,p}(aL')$.
To justify the threshold, apply the argument up to the first possible
violation of $d\le w^2$. The bound just obtained excludes that
violation for all sufficiently large $w$. Thus $H$ covers the
hypothesis of Lemma~\ref{lem:ordered}. The bit expansion in
Lemma~\ref{lem:valuation} adds $O_p((d+s)\log(2+a))$ to the
logarithmic cost of a step. By~\eqref{eq:listtime}, summing the
logarithmic branching and construction costs on a worst path and
including the block evaluations gives
\[
 O_{t,p,C}\big(L'\log(2b)+L'+aL'J\log(2J)+B'+J^2\big).
\]
This proves~\eqref{eq:fast}. Generation fills the mask arrays of
publicly fixed sizes, computes block answers for the actual records
and forms the terminal products. It never enumerates all $2^b$ strings.
\end{proof}

For fixed $t,G$, adding the estimates of Proposition~\ref{prop:fast}
over the primary components gives the evaluation bound in
Theorem~\ref{thm:primary}. For fixed $t,p$, if
$a=o(\sqrt{J/\log(2J)})$, the scalar evaluation time is $N^{o(1)}$.
At $a=O(\sqrt{J/\log(2J)})$ it is polynomial in $N$.
The quadratic key bound extends to $a=O(J)$ without the latter
time guarantee.

\section{Parameter Choices and the Remaining Loss}\label{sec:parameters}
\subsection{A Finite Uniform Recipe}
We record a way of choosing the constants of the uniform construction
without asymptotic cutoffs. Use $T_0=2048(J+2)+2$ and $U_0=2L2^J$.
For each nontrivial component separately, try $B=2^b$ for increasing
integers $b\ge 10$, with $q=BJ$. Choose the parameters of
Lemma~\ref{lem:counter}. There are enough primes already at every such
$b$. Indeed, by~\cite[Corollary 1, (3.5)--(3.6)]{RS}, their number is at least
\[
 \frac{1024B}{(b+10)\ln 2}
       \left(\frac{2(b+10)}{b+11}-1.25506\right)>32 B/b+1.
\]
Here $m_0\ge32$ and $m_0-1-B/\log(1024B)>2(d_0-1)$.
Use the following additional checks, where a binomial coefficient
with too large a lower index is taken to be zero.
\begin{equation}\label{eq:recipe}
\begin{gathered}
 F=e\binom{U_0}{s}(\ell-1)^s,\qquad
 X_*=K U_0(1+(4q+2)F)^{(K-1)T_0},\\
 2F X_*<2^q,\qquad
 16(w+1)^2\big(2^{16}(1+k_0(q+1))\big)^{(K-1)T_0}\le 2^B.
\end{gathered}
\end{equation}
Here $F$ counts probes per old label. For every scalar pad the two
records acquire $2q$ raw bits and one old flag. Including their
complements accounts for the factor $4q+2$.
Thus $X_*$ bounds the total number of labels, and $F X_*$
bounds the array length used for the cut. The last check covers
all word lengths and all subword visits. These tests suffice by
the preceding proofs. They eventually succeed, and the first successful
$B$ is $O(KJ\Lambda)$ by the argument following~\eqref{eq:bootstrap}
and the prime number theorem.
For the component of bit width $g'$ the key bound in bits is
\begin{equation}\label{eq:unifexplicit}
 X_*+(\ell-1)K g'\left(1+K T_0\,2^q+(1+\ell U_0)^{8S}\right)^{K-1}.
\end{equation}
The prefix factor $\ell-1$ counts the coordinates of $R$. Sum
over the at most two components or use the same recipe separately
within~\eqref{eq:hybrid}. In every case one can take the minimum with
the full point-vector bound. These finite estimates trade small
constants for a particularly simple description of the arrays.

\subsection{The Dependence on the Number of Servers}\label{sec:moreparties}
So far the number of servers was the smallest possible at fixed $t$
and sublinear key size. The dependence on $t$ can be reduced by
allowing more servers. The following is an application of the replicated
assignment in~\cite[Section 6]{Z}. A set of servers meets a holder set
if their intersection is nonempty.

\begin{corollary}\label{cor:more}
Let $n\ge2t+1$ and let $H_1,\ldots,H_k$ be a public family of
$(t+1)$-subsets of $[n]$ such that no $t$ servers meet all of them.
All the key bounds above hold with $K=k$ throughout, including in
$\Lambda$ and $D_p$. If $n\ge(t+1)^2$, one can take $k=t+1$.
For general $n$ a sufficient value of $k$ is at most
\[
 \min\left\{\binom{2t+1}{t},\
  \left\lceil \frac{\binom nt}{\binom{n-t-1}{t}}
                           \left(1+\ln\binom nt\right)\right\rceil\right\}.
\]
\end{corollary}
\begin{proof}
In Lemma~\ref{lem:holders} each coalition misses at least one
virtual record by assumption and misses at least one share at every
holder set by cardinality. The rest of the construction uses only
the number of records. The first choice restricts attention to
$2t+1$ parties. For the second, a uniformly chosen holder set
is disjoint from a given $t$-subset with probability
$\binom{n-t-1}{t}/\binom nt$. The union bound after independent
sampling gives failure probability at most $\exp(-1)$ at the indicated
size. A family can also be fixed by repeatedly covering at least the
average number of unserved coalitions. This family is part of the
public specification. For the square server count take disjoint
holder sets. Conversely, meeting $k$ nonempty sets takes at most
$k$ parties, so $t+1$ is minimal for this method.
\end{proof}

For example, at $t=2$ the five-server construction uses ten virtual
records, while nine servers suffice for three records. With $2t+1$
servers, $K=\Theta(4^t/\sqrt t)$ by Stirling's formula. Thus for any
fixed $\varepsilon>0$ the uniform key multiplier is $N^{o(1)}$ if
$t\le(1/4-\varepsilon)J$. For fixed $G$ the prime-power bound gives
the same conclusion for $t\le(1/2-\varepsilon)J$. With $(t+1)^2$
servers the corresponding sufficient conditions are
$t=o(\sqrt{w}/J^{3/2})$ uniformly in $G$, and $t=o(w/J^2)$ for
fixed $G$. Indeed $\log(2(t+1)J)=O(J)$ throughout the latter two
ranges. These are statements about key length. The fixed-parameter
evaluation bounds need not persist for growing $t$.

\subsection{What the Scalar Compression Saves}
In the counter argument the bit width of one partial sum is
$O(B+q)$. Keeping a separate sum for every logical digit in every
row would charge an extra factor $k_0$ in~\eqref{eq:states}.
The single sum avoids this cost. It does not reduce the number
of distinct physical probes. The dictionary still contains all
$s$-subsets of the incoming labels, with $s=32(\ell-1)e$ and
$e=\Theta(\log B)$. For fixed $t$ this costs $O(J\log J)$
in the logarithm per layer. The prime-field argument uses individual
labels, but its accuracy bound involves $p$ and its lift spends the
budget $a-1$. Obtaining the quadratic exponent with a constant
independent of both parameters remains open in this analysis.

\section{Private Information Retrieval from the Records}\label{sec:pir}
To prove Theorem~\ref{thm:pir}, we use the records of~\eqref{eq:identity}
before the dealer distributes the final DPF keys.

\subsection{Which Data Go to the Servers?}
Work over the two-element field $\F_2$, so addition is XOR. The client
has a secret address $\alpha$. Each server has the same database
$x=(x_0,\ldots,x_{N-1})$. The following table describes the two uses
of the construction. A holder is a party that receives a copy of a
record in Lemma~\ref{lem:holders}.
\begin{center}
\small
\begin{tabular}{@{}p{.27\linewidth}p{.33\linewidth}p{.33\linewidth}@{}}
\toprule
Data & DPF distribution & PIR query generation\\
\midrule
Record $q_i$ & Copy to its holders. & Send only to server $i$.\\[2pt]
Shares of coefficients used \emph{inside} a block &
Keep them inside the records. & Keep them inside the records.\\[2pt]
Final coefficients $c_{i,z}$ &
Share $\beta c_{i,z}$ among the holders. &
Keep $c_{i,z}$ at the client.\\
\bottomrule
\end{tabular}
\end{center}

\begin{proof}[Proof of Theorem~\ref{thm:pir}]
\emph{Queries.}
Set $t=r-1$ and consider $r$ disjoint holder sets of size $r$ in
Corollary~\ref{cor:more}. This gives $K=r$ records. The $r^2$ holders
will be useful for analysing an individual local function. The actual
PIR protocol contacts exactly $r$ servers.

Run the generation algorithm of Proposition~\ref{prop:fast} with
$p=2$, $a=1$ and $K=r$, stopping just before the final distribution in
Lemma~\ref{lem:holders}. This substitution also preserves the time
bounds. Up to that last distribution the algorithm uses the number
of records, their lists and their public labels. None of the steps
uses the names or number of holders. In particular the block estimates
in the proof of the proposition apply with any fixed $K=r$.

The client obtains $q_1,\ldots,q_r$ and bits $c_{i,z}$ satisfying,
for every $y$ and every outcome of its coins,
\begin{equation}\label{eq:piridentity}
 [y=\alpha]=\sum_{i=1}^r\sum_{z\in I_i}c_{i,z}F_{i,z}(q_i,y).
\end{equation}
The sets $I_i$ are public. The client sends $q_i$ to server $i$.
In particular, it keeps the final coefficients even if some are zero.

\emph{Privacy.}
Inside a block, any $r-1$ records hide the block address.
Conditional on the block records and the coefficients, the shares
of those coefficients seen by any $r-1$ servers are jointly uniform.
Each coefficient has an unseen share and each sharing uses fresh coins.
Independent randomness across blocks gives the same guarantee for their
concatenation. Section~\ref{sec:privacy} shows that the extra masks
preserve it. Thus the joint query distribution for any $r-1$ servers
is independent of $\alpha$. For a fixed database, their replies are
deterministic functions of their queries, so their full view has the
same property.

\emph{Replies and decoding.}
Server $i$ sends back the vector $A_i$ with entries
\begin{equation}\label{eq:piranswers}
 A_{i,z}=\sum_{y=0}^{N-1}x_y F_{i,z}(q_i,y),\qquad z\in I_i.
\end{equation}
The client multiplies each entry by its coefficient and adds. Changing
the order of two finite sums and applying~\eqref{eq:piridentity} gives
\[
 \sum_{i,z} c_{i,z} A_{i,z}
   =\sum_{y=0}^{N-1} x_y
      \underbrace{\sum_{i,z} c_{i,z}F_{i,z}(q_i,y)}_{[y=\alpha]}
   = x_\alpha .
\]
This proves both linearity statements and perfect correctness.
All queries can be sent together, and so can all replies.
No server sends a message to another server.

\emph{Communication and client work.}
The record bound and the count of terminal words in
Proposition~\ref{prop:fast} give
\[
                \sum_{i=1}^r (|q_i|+|I_i|)\le 2^{O_r(J^2)} .
\]
This counts both queries and replies. Here the client samples XOR
shares, binary coefficient shares and pads modulo powers of two.
All use a fixed number of fair bits. No rejection is needed, so the
generation bound holds in the worst case for this client. The weighted
sum and its indexing cost also fit the bound.

\emph{Computing the whole unit answer.}
For $x=e_y$, equation~\eqref{eq:piranswers} asks for all
$F_{i,z}(q_i,y)$ with $z\in I_i$. To see how to compute a single
entry, consider one of the hypothetical holders of $q_i$. It holds
no other record. Its local output with final share vector $b$ is
\[
                  \sum_{z'\in I_i} b_{z'}F_{i,z'}(q_i,y).
\]
Run this deterministic evaluation with $b$ equal to the basis vector
at $z$. The result is exactly $F_{i,z}(q_i,y)$. This is a possible
share vector for every fixed $q_i$ and every choice of the coefficients.
Another holder can always take the share needed to complete each sum.
The server can supply $b$ locally and never needs to see the coefficients.
For example, with three answer coordinates the outer
share $(0,1,0)$ selects the second coordinate. This vector has length
$|I_i|$. The other basis vector, $e_y$, has length $N$ and selects
a database position.

Even if the server repeats this calculation separately for every $z$,
it uses at most $2^{O_r(J^2)}$ evaluations. The cost of constructing
all the basis vectors fits the same bound. By~\eqref{eq:fast}, the
time $T_{\rm unit}$ for the entire vector satisfies
\begin{equation}\label{eq:pirunit}
 \log T_{\rm unit}
  = O_r\left(J^2+
          w\,\frac{(\log(2J))^3\log(2+\log(2J))}{J}\right)=o(w).
\end{equation}
Indeed $J^2/w$ and the fraction multiplying $w$ both tend to zero.
Since $w=\ceil{\log N}$, this is $N^{o(1)}$ time. A scan of all $N$
positions, adding the vectors for the 1s, takes $N^{1+o(1)}$ time.
No server needs a precomputed table about $x$. The client constructs all query tables from public
parameters, the target and its random bits. Section~\ref{sec:binary} gives an explicit
schedule including the treatment of small inputs.
\end{proof}

Merging final DPF keys could expose every record to a coalition.
Zyskind's separate question about reducing the number of virtual
records on exactly $2t+1$ DPF servers remains open here.

\subsection{An Explicit Binary Schedule}\label{sec:binary}
For $p=2$ and $a=1$ every surviving residual term shrinks. Using only
Sections~\ref{sec:keys}, \ref{sec:field}--\ref{sec:fast} and
Corollary~\ref{cor:more}, we obtain the sharper estimate
\begin{equation}\label{eq:binarytime}
 \log T_{\rm unit}=O_r(J^2+w j^3/J),\qquad j=\ceil{\log(2J)}.
\end{equation}

\paragraph{Inner blocks.}
Set $B=\ceil{J^2/j^2}$ and $L=\ceil{w/B}$, padding the last block
with zeros. Apply Theorem~\ref{thm:finite} to each block with $B$
address bits, $K=r$, $p=2$ and $a=g_p=1$. Share each inner decoder
bit across all $r$ records as in Proposition~\ref{prop:fast}. Pad each
block record to the bound $b$ in~\eqref{eq:finite}, which counts the
full record tree and one share for every decoder index.

The inner value of $J$ is $O(j)$. Thus $R_2,H_2=O_r(j)$ and
$\log(2b)=O_r(j^2)$ by~\eqref{eq:schedule}--\eqref{eq:finite}.
We can sharpen the inner evaluation bound here. Set $\mu=16C_2$.
By Lemma~\ref{lem:valuation} the active lengths shrink by a factor
at most $1-1/\mu$, so they sum to at most $\mu B$ per incorporation.
Each layer adds at most twice its active length to the old length.
The old length thus stays $O_r(B)$ over all $r-1$ incorporations.
By Lemma~\ref{lem:pass} each of the $O_r(j)$ layers on a path costs
$2^{O_r(Bj)}$ to list and substitute, including bit expansions.
Even counting $2^{O_r(B)}$ initial products, all coordinates and all
$2^B$ block addresses, the time is $2^{O_r(Bj^2)}=2^{O_r(J^2)}$.
This bound holds on arbitrary padded strings, with zero returned
for invalid encodings.

\paragraph{A fixed layer count.}
For the two lists in Proposition~\ref{prop:fast}, take
\[
 H=\mu(2J+1),\qquad
 T_{\rm long}=\mu\ceil{\log(4b)},\qquad
 T_{\rm short}=\mu\ceil{\log(2w+2)}.
\]
Use the elementary protocol of Section~\ref{sec:example}, with
$r-1$ independent random vectors and the last vector determined by
their sum and $e_\alpha$, when either inequality below fails.
\[
          bH\le L,\qquad
  2L+4(r-1)L(T_{\rm long}+T_{\rm short}+1)\le w^2 .
\]
Both tests hold eventually for each fixed $r$. Indeed,
$\log L=J-O(j)$ up to rounding, $\log(2b)=O_r(j^2)=o(J)$ and
$T_{\rm long}+T_{\rm short}=O_r(J)$. The finitely many remaining
sizes can be absorbed into the constants. All tests use integers.

In each incorporation start with at most $2L$ incoming bits.
Apply the ordered formula of Lemma~\ref{lem:ordered}, pausing at
length $H$ or less. The second test keeps $d\le w^2$ because the
$v$-degree bound in its proof gives an increase of at most $2s$
per layer. Thus $\ceil{\log(2d)}\le2J+1$ whenever $d\ge1$.
Each $\mu$ active layers at least halve the remaining length.
After $T_{\rm long}$ layers the length is at most $L/b$, including
paused terms by the first test. Expanding by assignments to the
touched block strings uses at most $L$ short bits. Another
$T_{\rm short}$ layers give length at most $H$. Apply the exit
rules of Section~\ref{sec:fast} throughout.

\paragraph{Cost.}
The logarithm of the long list length is
$O_r(B+\log(2b)+J)=O_r(B)$, and that of the short list is $O_r(J)$.
The logarithms of the record lengths and terminal-word counts are
$O_r(Bj^2+J^2)=O_r(J^2)$. Generation computes inner answers only for
the actual block records. Including the mask arrays and the terminal
products, this takes $2^{O_r(J^2)}$ time.
For the outer evaluation, geometric decrease on each of the two lists
gives $\sum s=O_r(L)$ on a path and $d=O_r(L)$ throughout.
There are $O_r(J)$ layers. The $d$ term in~\eqref{eq:listtime}
contributes $O_r(LJj)$ in total, and the $s$ term contributes $O_r(LJ)$.
The initial products cost $O_r(L\log(2b))$ in the logarithm.

At a list switch, the incoming product touches at most $L/b$ blocks.
Tabulating all
$2^b$ candidate strings per touched block during evaluation costs at
most $(L/b)2^b\,2^{O_r(J^2)}$ operations. This includes multiplying
up to $L$ labels since $\log L=O(J)$. The first test gives
$b\le L/H\le L$, and $L\ge w/B$ gives $J^2=o(L)$. The logarithmic
cost is therefore $O_r(\log L+b+J^2)=O_r(L)$. With at most $r-1$ switches per path, this fits the
$O_r(L)$ logarithmic cost of expanding the joint assignments.
Listing all answer coordinates adds $O_r(J^2)$ in the logarithm.
Substituting $B,L$ gives
\[
 O_r\big(J^2+L\log(2b)+L+LJj\big)=O_r(J^2+w j^3/J).
\]
This proves~\eqref{eq:binarytime} using only fresh bits and no advice.

\clearpage
\phantomsection

\medskip
\noindent\small\textbf{AI disclosure.} The mathematical arguments, computational
methods, and manuscript were primarily produced by GPT-6.3 Astra. The author
selected the research topic, provided the prompts, and requested further
investigations.
\end{document}